\documentclass[11pt,a4paper]{article}
\usepackage{jheppub}
\usepackage{hyperref}
\usepackage{amsthm,mathtools,bm,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{0.42em}{}{}
\renewcommand{\@fpheader}{}
\makeatother
\renewcommand{\afterLogoSpace}{}
\renewcommand{\afterProceedingsSpace}{\vskip 12pt}
\renewcommand{\afterTitleSpace}{\vskip 15pt}
\renewcommand{\afterRuleSpace}{\vskip 12pt}
\renewcommand{\afterAuthorSpace}{\vskip 15pt}
\renewcommand{\afterAffiliationSpace}{}
\renewcommand{\afterEmailSpace}{}
\renewcommand{\afterAbstractSpace}{\vskip 13pt}
\renewcommand{\afterKeywordsSpace}{\vskip 13pt}
\renewcommand{\afterTocRuleSpace}{\clearpage}
\toccontinuoustrue
\hypersetup{
  colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfborder={0 0 0},
  bookmarksdepth=2,
  pdftitle={Schur limits and fusion kernels for plane partitions},
  pdfauthor={Wentao Zeng},
  pdfkeywords={plane partitions, generalized Macdonald functions, quantum toroidal algebra, Schur functions}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ar}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathcal F}
\newcommand{\A}{\mathcal A}
\newcommand{\cP}{\mathcal P}

\newcommand{\cV}{\mathcal V}
\newcommand{\emp}{\varnothing}
\newcommand{\one}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\ad}{ad}

\allowdisplaybreaks[2]
\newcommand{\Cut}{\mathcal D}

\newcommand{\sprod}{\mathsf s}

\newcommand{\res}{\mathrm{res}}
\newcommand{\CT}{\operatorname{CT}}

\newcommand{\Up}{\mathsf U}
\newcommand{\Dn}{\mathsf D}
\newcommand{\Norm}{\mathcal N}

\newcommand{\X}{\mathsf X}

\title{Schur limits and fusion kernels for plane partitions}
\author{Wentao Zeng}
\abstract{We determine the continuous Schur limit of monic generalized Macdonald eigenvectors along the resonance $u_a=(t/q)^{a-1}$. A plane partition gives a single product of Schur functions precisely when its occupied sites admit no outgoing exchange. Otherwise the limiting right vector is triangular, and its dual is an orthogonal path vector in a tensor product of exterior powers. For positive integral shifts of the spectral ratios we prove that the kernel of the longest Fock interchange is the sum of the adjacent spectral kernels. This identifies the relations in the horizontal polynomial realization of the resonant quotient and gives its Cauchy expansion. We also classify the polynomial differential operators involving finitely many modes that preserve these relations. For a specified polynomial section and height bound $L>1$, a fourth-moment identity rules out a Gaussian kernel in every homogeneous system of polynomial generators. For the same height bounds, a four-box argument excludes nonnegative structure constants for associative graded products realizing one-box creation by multiplication and annihilation by a derivation.}
\begin{document}
\maketitle
\section{Introduction}

Which vector does a plane partition select when the Macdonald parameters coalesce? A plane partition of height at most $L$ is a chain $\pi=(\lambda^1\supseteq\cdots\supseteq\lambda^L)$ of ordinary partitions. In $L$ independent alphabets one can form the product $\sprod_\pi=\prod_a s_{\lambda^a}(X_a)$. It is an eigenvector of the decoupled Hamiltonian at $t=q$. The eigenvalue, however, records only the total number of boxes on each content diagonal. Even among the nested labels these data can lose information.

Zenkevich~\cite{Zen} proposed to specialize generalized Macdonald functions to geometric spectral parameters and to label the resulting states by plane partitions. The product specialization at $t=q$ also occurs in the study of generalized Macdonald functions at independent spectral weights~\cite{DenMM}. When those weights coalesce with $t/q$, the order of the specializations matters. We use the horizontal vertex operator and monic normalization of~\cite{BCS,FOS}. For the shape with layers $(2,1)$ and $(1)$ we find
\begin{equation}\label{1.1}
 \lim_{t\to q} M_{((2,1),(1))}(X_1,X_2)
 =s_{(2,1)}(X_1)s_{(1)}(X_2)-\tfrac12 s_{(2,2)}(X_1).
\end{equation}
The limit is taken after imposing $u_2/u_1=t/q$. At fixed generic $u_2/u_1$ the eigenvector does specialize to the product. The difference comes from a transfer of degree one between the two layers whose coefficient and spectral gap both vanish to first order. Theorem~\ref{8} gives the criterion for this phenomenon in every degree.

The inequalities for the admissible tuples and the corresponding irreducible resonant Fock modules were constructed in~\cite{FFJMM}. Plane partition modules with boundary conditions and the permutation symmetry of the parameters are known from~\cite{FJMM}. Here we keep the whole horizontal polynomial space until we have determined the kernel of the map to the allowed states. The affine Yangian and free fields give related constructions~\cite{Pro,WWJ,WWB}. Earlier constructions of three-dimensional Schur functions exhibit discrepancies in the Cauchy identity in degree four~\cite{M18,MorC,MT0,MT}. We specify the multiplication and the pairing before asking whether a change of generators can restore a Gaussian identity. These issues arise for a single basis vector indexed by a whole diagram. The Schur and Macdonald processes, which weight successive interlacing slices of a random diagram~\cite{OR,Vul,Ahn}, answer a different question.

We first separate the nested spectrum inside the full tensor product. Separation extends to one-box neighbours. Together with the generic Pieri rules of~\cite{BCS} this proves that the complementary generalized eigenspaces form a submodule. On the quotient we give the norm ratios and an explicit change of normalization implementing permutation of the axes for the energy and creation operators. A bound on the possible poles allows both a Jack degeneration and a calculation at $t=q$ without a simplicity assumption on the limiting Hamiltonian.

In the Schur limit an exchange of two occupied sites describes each resonant ribbon transfer. The successive occupations at a cut are the weights in a tensor product of exterior powers. Partial quadratic Casimirs identify the left eigenvectors with orthogonal path vectors. We use both sides of the spectral resolution to compute the kernel and its product. We obtain a formula at generic parameters by a different method. Zenkevich~\cite{Zen} described the two-layer selection of nested pairs using an interchange of Fock factors. For positive integral shifts the simple-pole theorem for the toroidal $R$-matrix~\cite{GN} converts its nullity into a walk count. A terminating reduction of the ordinary product basis then identifies the full kernel of the reversal with the sum of the adjacent relations. This also treats the shifted inequalities of~\cite{FFJMM}. Acting on the reverse Cauchy kernel of~\cite{BCS} gives a formula for the orthogonal expansion in the image of the reversal. At the Schur point its two boundary weights give the determinant integral.

The polynomial realization uses the highest power-sum length terms of invariant fermion bilinears. It extends degree by degree to the generic Macdonald and additive parameters. We specify the resulting multiplication because an ordered product of boson operators can give a different algebra~\cite{WWJ,WZW}.
We also determine which ordinary differential operators preserve the space of relations. In a finite sum of words in the power sums and their derivatives, the highest symbol can be tested on separated fermion moves. For unshifted diagrams of filtration bound $b$, this tests only matrix entries through degree $2b^2$.

The lack of positivity has a consequence independent of the choice of polynomial representatives. If one-box creation acts by multiplication and annihilation by derivation, a product of two dominoes cannot always be supported on diagrams containing both factors. The obstruction is the edge ratio in~\eqref{3.8}.

The distinction between a continuous limit and a genuine Jordan block is also useful in the full tensor product. The latter problem and the minimal spectral denominators are studied in~\cite{ZDen,ZRes}. The specialization of the reversed kernel to a weighted sum over plane partitions is developed in~\cite{ZFrame}.

\section{The resonant spectrum}

Write $q,s$ for independent variables, $t=s^{-1}$ and $r=(qs)^{-1}=t/q$. The $L$ alphabets have power sums $p_{a,k}=p_k(X_a)$ of degree $k$, and $\partial_{a,k}$ denotes the corresponding derivative. The tensor product $\F_L$ is the polynomial ring in all these variables, extended to the field of the parameters. For initially independent $u_a$ set
\begin{align}
 V_a(z)&=\exp\left(\sum_{k\ge1}\frac{1-s^k}{k}z^k
       \left(p_{a,k}+(1-r^k)\sum_{h<a}p_{h,k}\right)\right)
       \exp\left(\sum_{k\ge1}(q^k-1)z^{-k}\partial_{a,k}\right),\label{2.1}\\
 H&=\frac{1}{(1-q)(1-s)}
       \sum_{a=1}^L u_a\big(1-\CT_z V_a(z)\big).
       \label{2.2}
\end{align}
Every constant term acts by a finite sum in fixed degree. Our order of the three parameters in the conventions of~\cite{BCS} is $(q_1,q_2,q_3)=(s,q,r)$. In the conventions of~\cite{Zen}, $(t_1,t_2)=(q,s)$. The sign of the derivative in \eqref{2.1} matters. The vertex displayed in the preprint version of~\cite{Zen} has $1-q^k$ in this position. The choice $q^k-1$ in~\cite{BCS} gives $\CT_z V_1(z)p_{1,1}=(1-(1-q)(1-s))p_{1,1}$, in agreement with the stated box spectrum.

A box $b=(j,i,a-1)$ is in column $j+1$ and row $i+1$ of layer $a$. Put $\chi_b=q^js^i$ and $\X_b=u_a\chi_b$. For any tuple $T=(\lambda^1,\ldots,\lambda^L)$ let
\begin{equation}\label{2.3}
 P_T^\otimes=\prod_{a=1}^L P_{\lambda^a}(X_a;q,t),
 \qquad C_T=\sum_{b\in T}\X_b .
\end{equation}
The ordinary $P_\lambda$ are monic~\cite{Mac}. Write $S<T$ if every tail of $S$ has at most the size of the corresponding tail of $T$, with at least one strict inequality and equal total degrees. A term of \eqref{2.1} that uses an earlier alphabet transfers positive degree to it. The part preserving all layer sizes is diagonal by the ordinary Macdonald eigenvalue formula. Thus for generic spectral parameters the eigenvectors are characterized by
\begin{equation}\label{2.4}
 H G_T=C_TG_T,\qquad
 G_T=P_T^\otimes+\sum_{S<T}g_{ST}P_S^\otimes .
\end{equation}
The independent $u_a$ distinguish the layers and $q,s$ distinguish all boxes in one layer. Hence the generic spectrum is simple. Below we impose
\begin{equation}\label{2.5}
 u_a=r^{a-1},\qquad \X_b=q^{j-i}r^{a-1-i}.
\end{equation}
A nested tuple is precisely a finite order ideal in the coordinate order on $\Z_{\ge0}^2\times\{0,\ldots,L-1\}$. We use $\pi$ for such a tuple. An ordinary addition or removal is made in a single layer, subject only to the partition condition there. An admissible move also preserves nesting.

\begin{lemma}\label{1}
At \eqref{2.5} the eigenvalue $C_T$ is simple in the entire homogeneous component whenever $T$ is nested or is obtained from a nested tuple by one ordinary addition or removal.
\end{lemma}
\begin{proof}
For $d=j-i$ let $h_a(d)$ be the number of boxes of layer $a$ on that diagonal and put $i_0(d)=\max(0,-d)$. The rows on the diagonal start at $i_0(d)$ in zero-based coordinates. Consequently
\begin{equation}\label{2.6}
 (1-r^{-1})r^{i_0(d)}[q^d]C_T
   =\sum_{a=1}^L r^{a-1}-\sum_{a=1}^L r^{a-1-h_a(d)} .
\end{equation}
We read this as a Laurent identity in the independent variables $q,r$. It recovers the multiset of endpoints $a-1-h_a(d)$ at each $d$. For a nested tuple the endpoints are strictly increasing in $a$. A single move can destroy strictness on only one diagonal.

At both ends of the sequence of diagonals the labelled endpoints are $a-1$. Between adjacent diagonals every endpoint stays fixed or moves one step, with the same allowed direction for all layers. This follows by comparing successive diagonals of a partition on either side of the main diagonal. Two distinct endpoints cannot reverse order in a step. Thus on every stretch of distinct endpoints reached from either end the assignment is forced, even for a competing tuple with no nesting assumption. At a single remaining diagonal the weakly ordered list is forced as well. Recovering all the $h_a(d)$ recovers every layer. Triangularity gives algebraic multiplicity one.
\end{proof}

For each such $T$ of size $n$ form the operator
\begin{equation}\label{2.7}
 \cP_T=\prod_{\substack{|S|=n\\ S\ne T}}
       \frac{H-C_S}{C_T-C_S}.
\end{equation}
The product uses all tuples with their multiplicities. Cayley--Hamilton shows that \eqref{2.7} projects onto the indicated line even if another eigenvalue has Jordan blocks. In particular the following specialization is regular,
\begin{equation}\label{2.8}
 M_\pi=\cP_\pi P_\pi^\otimes=G_\pi\big|_{\res},
 \qquad HM_\pi=C_\pi M_\pi,\qquad
 \cP=\sum_{\pi\ {\rm nested}}\cP_\pi,\qquad \cV_L=\im\cP .
\end{equation}
Throughout, sums of projectors act degree by degree and $\res$ denotes \eqref{2.5}. The leading coefficient of $M_\pi$ is one. Appending empty layers does not change the polynomial. Indeed the extra terms of $H$ vanish on the old ring and the monic eigenvector remains unique. This proves the regularity needed for the stable plane partition prescription in~\cite{Zen}. Stability of the polynomial does not imply stability of every matrix element at a finite height bound.

\section{Pieri operators and changes of axis}

On $\F_L$ let $\Up$ multiply by $\sum_a p_{a,1}$ and let $\Dn=\sum_a r^{a-1}\partial_{a,1}$. For a partition $\lambda$ denote by $\psi_\lambda(b)$ the coefficient of $P_{\lambda+b}$ in $p_1P_\lambda$ and by $\psi^*_{\lambda+b}(b)$ the coefficient of $P_\lambda$ in $\partial_{p_1}P_{\lambda+b}$. We need the one-box rule~\cite{BCS,Mac}
\begin{equation}\label{3.1}
 \psi_\lambda(b)=\prod_{h=0}^{i-1}F(q^{\lambda_{h+1}-j}t^{i-h}),\qquad
 F(x)=\frac{(1-x/t)(1-rx)}{(1-x)(1-x/q)} .
\end{equation}
For $\psi^*_{\lambda+b}(b)$ use the transposed diagram and box in the formula for $\psi$, interchanging $q,s$. This follows also by taking the Macdonald adjoint and using the norm formula.

For an ordinary partition let $A(\lambda)$ and $R(\lambda)$ be its addable and removable boxes. The functions of the box weights in the toroidal Pieri rule are
\begin{align}
 g(z)&=\prod_{\tau\in\{q,s,r\}}\frac{1-\tau z}{1-\tau^{-1}z},\label{3.2}\\
 \Psi_\lambda(z)&=\frac{1-r/z}{1-1/z}\prod_{v\in\lambda}g(z/\chi_v)
 =\prod_{v\in A(\lambda)}\frac{1-r\chi_v/z}{1-\chi_v/z}
  \prod_{v\in R(\lambda)}\frac{1-r^{-1}\chi_v/z}{1-\chi_v/z}.
 \label{3.3}
\end{align}
These two forms follow by cancellation along the rows~\cite{BCS}. Write $A_b(T)$ for the coefficient going from $T$ to $T+b$ and $B_b(T)$ for the reverse coefficient. For independent $u_a$ the generalized Macdonald Pieri rules proved in~\cite{BCS} are
\begin{align}
 \Up G_T&=\sum_b A_b(T)G_{T+b},&
 A_b(T)&=\psi_{\lambda^a}(b)\prod_{c>a}\Psi_{\lambda^c}(\X_b/u_c),\label{3.4}\\
 \Dn G_S&=\sum_b B_b(S-b)G_{S-b},&
 B_b(T)&=\psi^*_{\lambda^a+b}(b)\prod_{c<a}\Psi_{\lambda^c}(\X_b/u_c).
 \label{3.5}
\end{align}
The two sums run over ordinary additions and removals, respectively. In \eqref{3.5} the weight $r^{a-1}$ already occurs in the definition of $\Dn$.

The issue in passing from the irreducible modules of~\cite{FFJMM,FJMM} to these formulas is the kernel inside $\F_L$. At a singular change of basis the action on the allowed labels alone does not determine what happens to vectors in the complementary generalized eigenspaces. The neighbour assertion in lemma~\ref{1} controls precisely these matrix elements.

\begin{theorem}\label{2}
At \eqref{2.5}, $\ker\cP$ is invariant under the horizontal quantum toroidal action of level $(L,0)$. The quotient is irreducible. Represent its vectors by their images in $\cV_L$ and denote the induced operators by bars. Then
\begin{equation}\label{3.6}
 \overline\Up M_\pi=\sum_{b} A_b(\pi)M_{\pi+b},\qquad
 \overline\Dn M_\pi=\sum_{b} B_b(\pi-b)M_{\pi-b},
\end{equation}
where the moves are admissible and all displayed edge coefficients are finite and nonzero. In particular $\cP\Up=\cP\Up\cP$ and $\cP\Dn=\cP\Dn\cP$.
\end{theorem}
\begin{proof}
In a forbidden removal from a nested target $\pi$ the removed box $b$ in layer $a$ is also present and removable in layer $a+1$. In \eqref{3.4} for the edge back to $\pi$ one has $\X_b/u_{a+1}=\chi_b/r$. The removable factor for $b$ vanishes. In a forbidden addition to $\pi$ the box is absent and addable in layer $a-1$. In \eqref{3.5} for the edge back to $\pi$ the addable factor vanishes at $\X_b/u_{a-1}=r\chi_b$.

To check all denominators, first consider an ordinary addition in layer $a$ ending at a nested target. In layer $c>a$ the argument of $\Psi$ corresponds to $(j+c-a,i+c-a)$, strictly southeast of $b$. Since $b$ is removable in the target layer $a$, this point cannot be a corner of any later layer. If $b$ is absent from the later layers, a zero would require a removable corner at $(j+c-a-1,i+c-a-1)$ or an addable one at $(j+c-a+1,i+c-a+1)$. Both are excluded. For an ordinary removal ending at a nested target, the argument in layer $c<a$ is at $(j-a+c,i-a+c)$. If the coordinates are nonnegative, the predecessors of $b$ in the target force this point to be interior. For an admissible move the earlier layer contains $b$ itself, excluding the two possible zeros as well. Negative coordinates cannot give poles, and a shifted point that could give a zero is covered by the same test.

For generic parameters, apply the spectral projector of a nested target on the left of \eqref{3.4} or \eqref{3.5}. Only the projectors of one-box neighbours can contribute on the right. By lemma~\ref{1} all these projectors and monic eigenvectors specialize regularly. The coordinate functional of each line is regular too, since the leading product coefficient is one. Thus the two zero tests remove all incoming arrows from nonnested sources, including in the presence of degeneracies elsewhere in the space. This proves \eqref{3.6} and the asserted kernel invariance for $\Up,\Dn$.

In the horizontal realization~\cite{BCS} the algebra is generated, up to its fixed central parameters, by $a_{\pm1}$ and $x^\pm_0$. The first pair is proportional to $\Dn,\Up$ and $x^+_0$ is affine in $H$. The regular operator $x^-_0$ commutes with $x^+_0$ at level $(L,0)$, hence with \eqref{2.7}. This proves invariance for all four generators. In particular multiplication by $\sum_a p_{a,k}$ descends for every $k$, since it is proportional to $a_{-k}$. Finally the eigenvalues of the nested labels are distinct also across degrees, by evaluation of their Laurent polynomials at $q=r=1$. A polynomial in $H$ extracts any one component of a finite vector in the quotient. By \eqref{3.6} we can remove boxes down to the vacuum and then reach any nested label. This proves irreducibility.
\end{proof}

The distinction between a quotient and a subspace is visible already on the vacuum. In the tensor product $\Up 1=\sum_a p_{a,1}$ while $M_{((1),\emp,\ldots)}=p_{1,1}$. On the quotient the former is $[L]_r$ times the latter, with $[L]_r=(1-r^L)/(1-r)$.

For two boxes write $b\parallel c$ if they are incomparable. Their weight ratio at resonance is never $1$ or a member of $\{q^{\pm1},s^{\pm1},r^{\pm1}\}$. Indeed a difference of coordinates equal to a multiple of $(1,1,1)$, possibly shifted by one signed unit vector, would make them comparable. Define the rational function
\begin{equation}\label{3.7}
 \Phi_\pi(z;K)=\frac{1-K/z}{1-1/z}\prod_{v\in\pi} g(z/\X_v).
\end{equation}
In particular $\Phi_\pi(z;r^L)=\prod_a\Psi_{\lambda^a}(z/u_a)$.

The ratio around a square is independent of a diagonal change of basis. Its additive counterpart and the residue rule for an edge occur in the affine Yangian action~\cite{Pro}. We compute the multiplicative factors for the projected horizontal operators, keeping the boundary parameter in the residue.

\begin{proposition}\label{3}
For two distinct admissible additions $b,c$ to $\pi$ and $E=A$ or $B$,
\begin{equation}\label{3.8}
 \frac{E_b(\pi) E_c(\pi+b)}{E_c(\pi) E_b(\pi+c)}
 =g(\X_c/\X_b).
\end{equation}
The product on a single edge is
\begin{equation}\label{3.9}
 A_b(\pi) B_b(\pi)=
 \frac{1}{1-r}\operatorname*{Res}_{z=\X_b}\Phi_\pi(z;r^L)\frac{dz}{z}.
\end{equation}
Consequently the quotient has a unique symmetric bilinear form with vacuum norm one, $H$ self-adjoint and $\overline\Up$ adjoint to $\overline\Dn$. Its orthogonal basis and squared norms satisfy
\begin{equation}\label{3.10}
 (M_\pi,M_\rho)=\delta_{\pi\rho}\Norm_\pi,\qquad
 \Norm_{\pi+b}/\Norm_\pi=B_b(\pi)/A_b(\pi).
\end{equation}
\end{proposition}
\begin{proof}
In different layers \eqref{3.8} follows from \eqref{3.3} and $g(1/x)=1/g(x)$. In one layer let $b$ be in the higher row and $x=\X_b/\X_c$. Adding $b$ changes just one factor in the rule for $c$. The ratio is $F(qx)/F(x)=1/g(x)$. For the reverse coefficients one can use transposition or the ordinary Macdonald adjoint. In the latter argument the ratio $\psi^*_{\lambda+b}(b)/\psi_\lambda(b)$ is the quotient of the two ordinary squared norms times $(1-t)/(1-q)$, which cancels between the two paths.

For \eqref{3.9} the factors outside layer $a$ are those in \eqref{3.4} and \eqref{3.5}. Within that layer take out the addable factor of $b$ from \eqref{3.3}. Its residue with $dz/z$ is $1-r$. The corners above $b$ give \eqref{3.1}. Indeed at row $h$ the putative addable and removable factors are $(1-rx)/(1-x)$ and $(1-x/t)/(1-x/q)$ with $x=q^{\lambda_{h+1}-j}t^{i-h}$. In a run of equal lengths the removable factor cancels the next addable factor. Transposition treats the other side and gives $\psi^*$. All remaining factors are regular and nonzero by the corner test in theorem~\ref{2}.

Any two orders of building $\pi$ differ by adjacent exchanges of incomparable boxes. To see this, move the first desired box to the front and repeat on the remaining poset. Equation \eqref{3.8} makes the ratios in \eqref{3.10} independent of the order. They give adjointness, and the simple spectrum proves uniqueness.
\end{proof}

We next fix the normalization required in a permutation of axes. Put
\begin{equation}\label{3.11}
 f(z)=\frac{(1-qz)(1-sz)(1-rz)}{(1-z)^3},\qquad
 W_b(\pi)=\prod_{\substack{v\in\pi\\v\parallel b}}f(\X_b/\X_v).
\end{equation}
There is a unique choice $\widehat M_\pi=d_\pi M_\pi$ such that
\begin{equation}\label{3.12}
 d_\emp=1,\qquad \frac{d_{\pi+b}}{d_\pi}=\frac{A_b(\pi)}{W_b(\pi)} .
\end{equation}
In fact $f(z)/f(1/z)=g(z)$, so the right side has path ratio one. For a polynomial $p$ the operator $p(\ad H)\overline\Up$ has coefficient $p(\X_b)W_b(\pi)$ in the new basis. Rational functions regular at all relevant weights are allowed by finite interpolation.

\begin{corollary}\label{4}
In degrees at most $n$ choose a height bound $L\ge n$. In the normalized bases the vacuum-preserving maps
\begin{equation}\label{3.13}
 \widehat M_\pi(q,s,r)\longmapsto
 \widehat M_{\sigma\pi}\big(\sigma(q,s,r)\big),\qquad \sigma\in S_3 ,
\end{equation}
intertwine $H$ and all $p(\ad H)\overline\Up$ between the parameter choices, on edges in this range. They obey the permutation relations. They also intertwine the lowering operators with edge coefficients
\begin{equation}\label{3.14}
 \frac{1}{W_b(\pi)}
 \operatorname*{Res}_{z=\X_b}\Phi_\pi(z;K)\frac{dz}{z},
\end{equation}
for the same extra parameter $K$ on both sides. These statements are compatible under enlargement of $L$ by identifying the normalized labels.
\end{corollary}
\begin{proof}
The simultaneous permutation preserves every box weight and every incomparability. Formulae \eqref{3.7} and \eqref{3.11} are symmetric in the three parameters. They give all the required matrix entries and the group law follows on the labelled basis. Vacuum preservation together with the creation operators determines the maps uniquely, since interpolation separates addable boxes.
\end{proof}

At $K=r^L$ the operator in \eqref{3.14} is $(1-r)\overline\Dn$. If an axis is changed with $L$ fixed, the value $r^L$ associated with the height bound generally changes as well. Holding $K$ fixed isolates this boundary factor. This construction gives explicit linear maps for the indicated operators in the horizontal coordinates. It uses the same parameter symmetry that occurs in the MacMahon representation~\cite{FJMM}. A substitution in the original power sums cannot realize \eqref{3.13} for the exchange of the second and third axes, even allowing nonzero changes of normalization. The square $p_{1,1}^2$ is a combination of the two first-layer degree-two eigenvectors with both coefficients nonzero. One of these lines would move to the two-layer line. The square of the image of $p_{1,1}$ remains in the first alphabet.

\section{Specialization and the additive limit}

Two different degenerations of \eqref{2.5} will be needed. The differences $C_T-C_S$ in \eqref{2.7} can vanish to high order in either degeneration. A more restrictive description of the poles comes from adding one box at a time.

\begin{lemma}\label{5}
In fixed degree, the entries of the generic change of basis to $G_T$, its inverse and the individual spectral projectors have no spectral-parameter denominators except factors of
\begin{equation}\label{4.1}
 u_a q^j s^i-u_c q^{j'}s^{i'}
\end{equation}
and Laurent monomials. For the projectors and monic eigenvectors of lemma~\ref{1}, all factors vanishing identically on \eqref{2.5} can be cancelled before specialization.
\end{lemma}
\begin{proof}
Build a tuple layer by layer starting with the first. While adding $b$ to layer $a$ work in exactly $a$ alphabets. For a partial tuple $T$ the formula
\begin{equation}\label{4.2}
 G_{T+b}=
 \frac{1}{\psi_{\lambda^a}(b)}
 \prod_{c\ne b}\frac{H-C_{T+c}}{\X_b-\X_c}\ \Up G_T
\end{equation}
uses the other ordinary additions $c$ in those alphabets. It follows from \eqref{3.4}, since the coefficient for the last layer has an empty product. Extending by empty layers preserves every vector thus obtained. The product-to-eigenvector matrix is unitriangular, so its inverse is a finite sum of powers of its strict triangular part with alternating signs. This proves the pole bound, including for the projectors. For a label in lemma~\ref{1}, \eqref{2.7} is a second expression whose denominators are nonzero on \eqref{2.5}. In the Laurent polynomial ring a reduced denominator divides both available denominators. This proves the cancellation.
\end{proof}

This bound distinguishes regularity from simplicity at numerical parameters. On the resonance the reduced denominators of the nested projectors divide products of Laurent monomials and nonzero binomials $1-q^u r^v$. Indeed the construction above introduces only these types of factors, since \eqref{3.1} and the ordinary Macdonald tableau formula~\cite{Mac} have binomial denominators and unitriangular inversion introduces no others. Therefore the projectors continue to every multiplicatively independent pair $q,r$ of nonzero complex numbers. Rank and mutual annihilation of distinct idempotents persist by rational identities. For $q=2,r=5$, even though the pair is multiplicatively independent, the nested tuple $((2),(1),(1))$ and the tuple $(\emp,(1,1),(1,1))$ both give $C_T=33$. The raw expression \eqref{2.7} at these numbers needs the indicated cancellation.

The same argument continues the commuting diagonal operators on the quotient
\begin{equation}\label{4.3}
 \mathsf H_m=\sum_\pi\left(\sum_{b\in\pi}\X_b^m\right)\cP_\pi,\qquad
 \mathsf H_m M_\pi=\left(\sum_{b\in\pi}\X_b^m\right)M_\pi .
\end{equation}
In degree $n$ the first $n$ of these distinguish all nested labels at such a pair. The power sums recover the weight multiset, which records the multiplicities along lines parallel to $(1,1,1)$. Each line meets an ideal in an initial segment. In particular a numerical collision of $H=\mathsf H_1$ on the quotient does not by itself signal a singularity of the distinguished basis.

The following consequence of the proof will also be used at the Schur point. Set $u_a=\exp(\epsilon z_a)$ with independent slopes $z_a$, and vary $q,r$ along either of the curves
\begin{align}
 q&=\exp(\epsilon h_1),& s&=\exp(\epsilon h_2),&
 r&=\exp(\epsilon h_3),& h_1+h_2+h_3&=0,\label{4.4}\\
 q&\ \text{fixed},& s&=q^{-1}\exp(-\epsilon),&
 r&=\exp(\epsilon).&&\label{4.5}
\end{align}
The resonant slopes are $z_a=(a-1)h_3$ in \eqref{4.4} and $z_a=a-1$ in \eqref{4.5}. Here $h_1,h_2$ in the first curve and $q$ in the second are generic. For a reduced entry in lemma~\ref{5} regular on \eqref{2.5}, the first nonzero coefficient of its denominator in $\epsilon$ remains nonzero at the resonant slopes. Indeed a cross-layer factor in \eqref{4.1} has order zero or one. A nonzero constant term is independent of the slopes. A linear leading term could vanish on those slopes only if the two monomials agreed identically on \eqref{2.5}. Factors independent of $u$ are unaffected. Thus if the entry has a finite limit for independent slopes, all lower coefficients of its numerator vanish identically in the slopes. Its limit on the resonant curve is obtained by substituting the resonant slopes in that generic limit after cancellation. This argument applies entry by entry, with no requirement on the eigenvalue gaps after degeneration.

Let $\mathsf n=\sum_{a,k} k p_{a,k}\partial_{a,k}$. On the first curve $H=\mathsf n+O(\epsilon)$. To leading order the only constant term with one creation and one annihilation has matching indices and contributes $k p_{a,k}\partial_{a,k}$ after the normalization in \eqref{2.2}. Every cross-layer term costs at least one further power of $\epsilon$.

The generalized Jack limit at independent slopes is known~\cite{OJack}. We need simultaneous regularity of the monic vector, the projector and the quotient norm at the prescribed slopes, where coincidence of first content sums is possible.

\begin{theorem}\label{6}
On the resonant curve \eqref{4.4} the vectors $M_\pi$, the rank-one projectors $\cP_\pi$ and the norms $\Norm_\pi$ have finite limits. The limiting vectors $J_\pi$ have leading product of monic Jack functions of parameter $-h_1/h_2$. With $c_b=jh_1+ih_2+(a-1)h_3$ one has
\begin{equation}\label{4.6}
 \left.\frac{H-\mathsf n}{\epsilon}\right|_{\epsilon=0} J_\pi
   =\left(\sum_{b\in\pi}c_b\right)J_\pi .
\end{equation}
The limiting projectors are disjoint idempotents of rank one, and the norms remain nonzero. The normalized creation coefficients of \eqref{3.11} tend to
\begin{equation}\label{4.7}
 \prod_{\substack{v\in\pi\\v\parallel b}}
 \prod_{\alpha=1}^3\frac{c_b-c_v+h_\alpha}{c_b-c_v}.
\end{equation}
\end{theorem}
\begin{proof}
At independent slopes each addable gap in \eqref{4.2} has order one in $\epsilon$. Within a layer this follows from distinct coordinates and across layers from independence. On the output degree the numerator in each factor is $O(\epsilon)$. Ordinary monic Macdonald functions have the stated Jack limit~\cite{Mac}, and \eqref{3.1} has a finite nonzero limit for each addition. Induction gives finite vectors, then unitriangularity gives finite inverses and projectors. Lemma~\ref{5} and the slope argument now apply to the nested labels. The limiting projectors retain their trace and multiplication laws. Expanding \eqref{2.4} gives \eqref{4.6}. In \eqref{3.3} each corner factor used on an admissible edge is a quotient of differences of monomials distinct on \eqref{2.5}. Its leading quotient is nonzero by genericity of $h_1,h_2$. This proves the norm assertion. Incomparability excludes zero differences in \eqref{4.7} and in its numerator.
\end{proof}

For example, the first-layer partitions $(4,1,1)$ and $(3,3)$ have the same eigenvalue $6h_1+3h_2$ in \eqref{4.6}. Their second content moments differ by $4h_1^2-6h_1h_2+2h_2^2$. More generally, if $Q_\pi$ denotes the limiting projector, the commuting operators
\begin{equation}\label{4.8}
 \mathsf I_m=\sum_\pi\left(\sum_{b\in\pi}c_b^m\right)Q_\pi,\qquad
 \mathsf I_m J_\pi=\left(\sum_{b\in\pi}c_b^m\right)J_\pi
\end{equation}
separate the lines. In degree $n$ the first $n$ power sums determine the multiset of contents by Newton's identities. Equal contents differ in position by a multiple of $(1,1,1)$, and an ideal occupies an initial interval of each such line. This is a spectral construction of the higher operators. The box factors in \eqref{4.7} give the familiar affine Yangian ratio $\prod_\alpha(z+h_\alpha)/(z-h_\alpha)$ between two orders~\cite{Pro}. Identifying specific free-field coordinates requires additional information about products.

\section{The continuous Schur limit}

On \eqref{4.5} use the product Macdonald basis at the moving parameters. Its value at $\epsilon=0$ is the orthonormal product Schur basis $\sprod_T$ for the tensor Hall form. In fixed degree choose $N,M$ large enough for the partitions under consideration, for instance both larger than the degree. Record layer $a$ by the occupied sites
\begin{equation}\label{5.1}
 R_a(T)=\{\lambda^a_i-i:1\le i\le N\}\subseteq\{-N,\ldots,M-1\},\qquad
 n_a(d)=\#\{x\in R_a(T):x\ge d\}.
\end{equation}
Here partition parts have their usual indices starting at one. Increasing a row by one moves a particle one site to the right. Thus $n_a(d)=h_a(d)+i_0(d)$, since a box of content $d$ crosses exactly the cut between $d-1$ and $d$. A tuple is nested if and only if $n_1(d)\ge\cdots\ge n_L(d)$ at every cut.

The zeroth order eigenvalue is $\sum_d q^d\sum_a h_a(d)$. Equality of these Laurent polynomials fixes the number of occupied colours at every site by taking differences of adjacent cut counts. We call the corresponding set of tuples a block. Within a block we write $S\succeq T$ if
\begin{equation}\label{5.2}
 \sum_{a\le k} n_a^S(d)\ \ge\ \sum_{a\le k} n_a^T(d)
 \qquad\text{for every }k,d .
\end{equation}
The superscript specifies the tuple when needed. Consider a move with
\begin{equation}\label{5.3}
 a<b,\qquad x<y,\qquad
 x\in R_a\setminus R_b,\qquad y\in R_b\setminus R_a .
\end{equation}
Exchange $x$ and $y$ between these two layers. If $T$ becomes $S$, the move strictly increases \eqref{5.2}. Give it the sign
\begin{equation}\label{5.4}
 \eta(T,S)=-(-1)^{\#(R_a\cap(x,y))+\#(R_b\cap(x,y))}.
\end{equation}
No two different moves out of $T$ have the same endpoint.

\begin{lemma}\label{7}
In a block the first-order matrix of $H$ on \eqref{4.5}, in the moving basis, has diagonal
\begin{equation}\label{5.5}
 \ell_T(z)=\sum_d q^d\sum_a
 \left((z_a-i_0(d))h_a(d)-\binom{h_a(d)}2\right)
\end{equation}
and off-diagonal entries precisely
\begin{equation}\label{5.6}
 K_{ST}=\eta(T,S)\sum_{x<d\le y}q^d
\end{equation}
for the exchanges \eqref{5.3}.
\end{lemma}
\begin{proof}
Differentiation of \eqref{2.3} gives \eqref{5.5}. Let $H_b$ be the one-layer operator in layer $b$ with unit weight. In the cross-layer exponential of \eqref{2.1} a term with two or more earlier power sums is $O(\epsilon^2)$. The part linear in an earlier alphabet $a<b$ contributes
\begin{equation}\label{5.7}
 u_b\sum_{k\ge1}(1-r^k)p_{a,k}[\partial_{b,k},H_b].
\end{equation}
Indeed commuting the derivative through the creation exponential produces $(1-s^k)z^k/k$. We can evaluate the remaining operators at $\epsilon=0$ and replace $(1-r^k)/\epsilon$ by $-k$.

The Murnaghan--Nakayama rule~\cite{Mac} makes $k\partial_{b,k}$ remove a ribbon and $p_{a,k}$ add one. The commutator multiplies the removal by the sum of $q^d$ over the removed ribbon. A ribbon corresponds to moving a particle by $k$ sites. Its contents are the cuts crossed and its height counts intervening particles. The total diagonal counts are preserved precisely when the two intervals of cuts agree. This is \eqref{5.3}, with the signs and weights of \eqref{5.4} and \eqref{5.6}.
\end{proof}

Write $\ell_T$ for \eqref{5.5} at $z_a=a-1$. We identify a functional on the Schur basis with its representing vector for the Hall form. The adjoint in this form will be denoted by a dagger. All vectors below will ultimately have rational coordinates.

\begin{theorem}\label{8}
For each nested $\pi$, the specialization $r\to1$ at fixed generic $q$ of the resonant eigenvector and its projector exists and satisfies
\begin{equation}\label{5.8}
 M_\pi\longrightarrow w_\pi,\qquad
 \cP_\pi\longrightarrow w_\pi\, l_\pi^\dagger,\qquad
 (w_\pi)_\pi=(l_\pi)_\pi=1 .
\end{equation}
The right vector is supported on tuples reached by exchanges from $\pi$ and the left vector on tuples reached by reversed exchanges. On those sets their nonleading coefficients are given recursively by
\begin{equation}\label{5.9}
 (w_\pi)_S=\frac{\sum_{T\to S}K_{ST}(w_\pi)_T}{\ell_\pi-\ell_S},
 \qquad
 (l_\pi)_S=\frac{\sum_{S\to T}K_{TS}(l_\pi)_T}{\ell_\pi-\ell_S}.
\end{equation}
In particular $w_\pi=\sprod_\pi$ if and only if there is no exchange \eqref{5.3} out of $\pi$.
\end{theorem}
\begin{proof}
First take independent slopes. When a tuple is strictly below $\pi$ in tail sizes, its first-order diagonal differs from that of $\pi$, since the coefficients of the slopes evaluated at $q=1$ record the layer sizes. The same holds strictly above $\pi$. In triangular substitution the off-diagonal entries of $H$ are all $O(\epsilon)$. A denominator is a unit outside the block and has order one for a strict tail comparison inside the block. Induction for the right vector and its monic left functional gives finite limits. Outside the block the coefficients tend to zero. Inside the block only the first-order transfers survive, giving \eqref{5.9} with the independent slopes. The two leading coefficients are one because the strict lower and strict upper tail supports do not meet.

We check the denominators when $z_a=a-1$. At any cut put $\delta_a=n_a^S(d)-n_a^\pi(d)$. The coefficient of $q^d$ in the gap is
\begin{equation}\label{5.10}
 [q^d](\ell_\pi-\ell_S)
   =\sum_a (n_a^\pi(d)-a)\delta_a+\tfrac12\sum_a\delta_a^2 .
\end{equation}
For $S\succeq\pi$ the first sum is nonnegative by summation by parts, since $n_a^\pi(d)-a$ is strictly decreasing and $\sum_a\delta_a=0$. The gap is a nonzero Laurent polynomial for $S\ne\pi$.

For $S\preceq\pi$ take the first site in descending order at which the colour sets differ. Let $k_a$ be the common counts before this site and $I,J$ the sets added there for $\pi,S$, respectively. The local diagonal, up to a common shift, is $-\tfrac12\sum_a n_a(n_a+1-2a)$. At this first difference the gap equals
\begin{equation}\label{5.11}
 -\sum_{a\in I}(k_a+1-a)+\sum_{a\in J}(k_a+1-a).
\end{equation}
The initial segments of $I$ have at least as many members as those of $J$, with a strict inequality somewhere. Since $k_a+1-a$ is strictly decreasing, \eqref{5.11} is negative. In particular the gap does not vanish identically.

The generic limiting recursions are therefore regular at the specified slopes on the supports where they are needed. The pole argument following lemma~\ref{5} justifies taking this value for the original resonant projector and vector. If there is no exchange, \eqref{5.9} gives precisely the product. If there is an exchange, the corresponding coordinate of the first-order matrix acting on $\sprod_\pi$ is nonzero by \eqref{5.6}. The product alone cannot be its eigenvector.
\end{proof}

For the diagram in \eqref{1.1} the only exchange has $x=-1$, $y=0$. It gives the target $((2,2),\emp)$, transfer $-1$ and gap $2$. The full two-parameter coefficient of $P_{(2,2)}(X_1;q,t)$ can also be obtained before any degeneration. Only a transfer of degree one is possible and \eqref{5.7} is exact for that entry. The coefficient is
\begin{equation}\label{5.12}
 \frac{r(1-r)}{r-r^{-1}}F(qt)
 =-\frac{r^2(q-1)(qr+1)}{(r+1)(q^2r-1)} .
\end{equation}
This yields $-1/2$ at $r=1$. For independent $u_a$ the same calculation gives $u_2(1-r)F(qt)/(u_2-u_1/r)$, which tends to zero at fixed generic $u_2/u_1$. More generally set $r=\exp(\epsilon)$ and $u_2/u_1=\exp(z\epsilon)$ with $z\ne-1$. Since $F(qt)$ tends to one, the numerator after division by $u_1$ is $-\epsilon+O(\epsilon^2)$ and the denominator is $(1+z)\epsilon+O(\epsilon^2)$. Thus this coordinate tends to $-1/(1+z)$. The distinction in \eqref{1.1} concerns the continuous specialization of the monic resonant family. Direct diagonalization at $r=1$ permits a product basis in the tensor space.

The edge coefficients in \eqref{3.6} have finite nonzero limits $A_b^0,B_b^0$. To see this, a factor in \eqref{3.3} with a different content tends to one. For a corner $v$ of the same content in a later layer $c>a$, write $p=c-a+i-i_v$ with $i_v$ the zero-based row of $v$. The factors for an addable and a removable corner tend respectively to $(p+1)/p$ and $(p-1)/p$. Here $p\ge1$ and $p\ge2$ in the removable case since the later layer lacks $b$. For an earlier layer $c<a$ containing $b$, $p\le-1$ and $p\le-2$ in the addable case. The same quotients are again nonzero. The ordinary coefficients tend to one. Thus \eqref{3.10} gives finite nonzero norms at the Schur point.

\section{Orthogonal paths and the Cauchy kernel}

We use the finite site interval in \eqref{5.1}. Let the standard basis of the exterior power
\begin{equation}\label{6.1}
 \bigwedge\nolimits^{NL}\big(\C^L\otimes\C^{M+N}\big)
\end{equation}
be ordered first by colour $a$, then by decreasing site. The weight space with $N$ particles of each colour is isometric to the span of $\sprod_T$ with every layer inside the rectangle $(M^N)$. For a set of sites $R$ let $E^R_{ij}$ replace colour $j$ by $i$ at one site in $R$, summed over those sites with the exterior signs. Put $H_i^R=E^R_{ii}$. For disjoint site sets define
\begin{equation}\label{6.2}
 h_R=-\tfrac12\sum_i(H_i^R)^2+\sum_i(i-\tfrac12)H_i^R,\qquad
 r_{RT}=\sum_{i<j} E_{ij}^R E_{ji}^T,\qquad
 \Cut_R=h_R+r_{R,R^c}.
\end{equation}
Use $\Cut_d$ for $R=\{x:x\ge d\}$. Each summand of $r_{R,R^c}$ exchanges colours at two sites. Reordering the two annihilations and creations as two moves within individual colours contributes a minus sign, followed by the two ribbon signs. Thus the restriction to balanced weights has exactly \eqref{5.4} for the moves crossing $d$. The diagonal is
\begin{equation}\label{6.3}
 D_d(T)=-\tfrac12\sum_a n_a^T(d)\big(n_a^T(d)+1-2a\big).
\end{equation}
Within a block the matrix of lemma~\ref{7} at resonance is $\sum_d q^d\Cut_d$ up to the scalar vacuum shift $-\sum_d q^d D_d(\emp)$. We include only cuts in the site interval.

\begin{lemma}\label{9}
The operators $\Cut_d$ commute. The vectors in theorem~\ref{8} are independent of $q$ and satisfy
\begin{equation}\label{6.4}
 \Cut_d w_\pi=D_d(\pi)w_\pi,\qquad
 \Cut_d^\dagger l_\pi=D_d(\pi)l_\pi .
\end{equation}
\end{lemma}
\begin{proof}
Take disjoint sets $R,T,U$ with union the full interval. In $[\Cut_R,\Cut_{R\cup T}]$, use $h_{R\cup T}=h_R+h_T-\sum_i H_i^R H_i^T$ and $[r_{RT},h_{R\cup T}]=0$. The remaining terms are
\begin{equation}\label{6.5}
 [r_{RU},-\textstyle\sum_i H_i^R H_i^T]
 +[r_{RT},r_{RU}]+[r_{RT},r_{TU}]+[r_{RU},r_{TU}] .
\end{equation}
For a repeated pair $i<j$, the third term gives $E_{ij}^R(H_j^T-H_i^T)E_{ji}^U$, cancelled by the first. For $i<j<k$ the second and fourth terms give, respectively,
\begin{align*}
 E_{ik}^R(E_{ji}^T E_{kj}^U-E_{kj}^T E_{ji}^U),\qquad
 (E_{jk}^R E_{ij}^T-E_{ij}^R E_{jk}^T)E_{ki}^U .
\end{align*}
The distinct-index terms of the third commutator are the negatives of these expressions by the matrix unit relations. This proves commutativity.

Each $\Cut_d$ preserves the span of the tuples above $\pi$ in \eqref{5.2}. On this span the eigenvalue of $\sum_d q^d\Cut_d$ corresponding to $\pi$ is simple by \eqref{5.10}. Commutativity then gives the first equation of \eqref{6.4} by its leading coefficient. Use \eqref{5.11} on the lower span for the second. These are systems over the rationals with a unique solution after fixing the leading coefficient, so the vectors are independent of $q$. In particular the right recursion in \eqref{5.9} may be evaluated at $q=1$ after taking the Schur limit, by positivity of the nonzero gaps in \eqref{5.10}.
\end{proof}

Let $\Pi$ be the orthogonal projector onto the subspace transforming by $\det^N$ under the colour group $\GL_L$. We refer to this subspace as the singlet space. It is contained in the balanced weights. Adding an empty site at the right or a completely filled site at the left of the interval appends a trivial or determinant factor, respectively. The identifications preserve the projector on balanced weights. In the colour order the reordering sign for adding a full site is constant on that weight space. Hence $\Pi$ stabilizes on each homogeneous component.

In a block, let $m_d$ be the number of particles at site $d$. Changing to site order identifies the block of \eqref{6.1} with fixed occupations, before restricting the colours, with
\begin{equation}\label{6.6}
 \bigotimes_{d=M-1,\ldots,-N}\bigwedge\nolimits^{m_d}\C^L .
\end{equation}
Successive exterior Pieri rules~\cite{Mac,FH} give orthogonal paths of irreducible summands. To end in $(N^L)$ a path must have dominant intermediate weights with increments consisting of $m_d$ distinct unit vectors at each site. These are exactly the sequences $(n_a^\pi(d))_{a=1}^L$ for nested $\pi$ in the block. The final line of each path is one-dimensional. Denote the projection of $\sprod_\pi$ onto its own path line by $v_\pi$ and put $\gamma_\pi=\|v_\pi\|^2$.

\begin{theorem}\label{10}
The path vectors $v_\pi$ are nonzero and form an orthogonal basis of the singlet space. The right and left specializations satisfy
\begin{equation}\label{6.7}
 \Pi w_\pi=v_\pi,\qquad l_\pi=v_\pi/\gamma_\pi,\qquad
 \cP_\pi\big|_{r=1}=w_\pi v_\pi^\dagger/\gamma_\pi .
\end{equation}
In the stable space the ordinary one-box operators at $r=1$ act by
\begin{align}
 \left(\sum_a p_{a,1}\right)v_\pi
   &=\sum_{b}A_b^0(\pi)v_{\pi+b},&
 \left(\sum_a\partial_{a,1}\right)v_\pi
   &=\sum_{b}B_b^0(\pi-b)v_{\pi-b} .\label{6.8}
\end{align}
The sums are over admissible moves. In particular
\begin{equation}\label{6.9}
 \gamma_\emp=1,\qquad
 \frac{\gamma_{\pi+b}}{\gamma_\pi}=\frac{B_b^0(\pi)}{A_b^0(\pi)},\qquad
 \Norm_\pi\big|_{r=1}=\gamma_\pi .
\end{equation}
\end{theorem}
\begin{proof}
For an irreducible representation $V_\lambda$ tensored with an exterior power, a nonzero highest vector has nonzero projection onto the highest weight line in the first factor tensored with the second factor. Indeed choose a maximal first-factor weight occurring in it. Each simple raising operator in the first factor must kill that component, since no higher first-factor component can cancel its image. Only the highest weight can have this property. For a prescribed Pieri increment the corresponding weight in the exterior factor is one-dimensional. Iterating along the path proves a nonzero coefficient at $\sprod_\pi$. Every other tuple in this line is $\preceq\pi$, since the weight at any prefix of sites is a weight of the representation with highest weight $n^\pi(d)$. This also shows that the coefficient of $\sprod_\pi$ in $v_\pi$ equals $\gamma_\pi>0$.

For the cut $R$ let $E_{ij}$ without superscript act on all sites. The quadratic Casimir in the initial tensor factors is
\begin{equation}\label{6.10}
 C_R^{(2)}=\tfrac12\sum_i H_i^R(H_i^R+L+1-2i)
               +\sum_{i<j} E_{ji}^R E_{ij}^R .
\end{equation}
Expanding \eqref{6.2} gives
\begin{equation}\label{6.11}
 \Cut_R=-C_R^{(2)}+\tfrac L2\sum_i H_i^R+\sum_{i<j}E_{ji}E_{ij}^R .
\end{equation}
The adjoint of the last term annihilates the singlet space. On the path through $n^\pi(d)$ the Casimir has its highest weight eigenvalue, obtained from the diagonal in \eqref{6.10}. Thus $\Cut_d^\dagger v_\pi=D_d(\pi)v_\pi$. Uniqueness on the lower span in lemma~\ref{9} implies $l_\pi=v_\pi/\gamma_\pi$. The right and left vectors of the limiting projectors are biorthogonal by \eqref{2.7}. Expanding $\Pi w_\pi$ in the path lines now gives \eqref{6.7}.

In the stable exterior space $\sum_a p_{a,1}$ is the sum of the one-site moves to the right over all colours, by the ordinary Pieri rule. It commutes with the colour action, as does its Hall adjoint. This can be checked with sufficiently many empty and full boundary sites for both degrees involved. By \eqref{6.7}, $\Pi\cP|_{r=1}=\Pi$. Apply $\Pi$ to the limit of \eqref{3.6} to get \eqref{6.8}. Adjointness gives \eqref{6.9} and the vacuum fixes the normalization.
\end{proof}

The norm recursion also admits a product read in a single pass over the sites. Put $S_d=\{a:d\in R_a(\pi)\}$ and take the counts just before site $d$, namely $k_i=n_i^\pi(d+1)$. Then
\begin{equation}\label{6.12}
 \gamma_\pi=\prod_{d=M-1,\ldots,-N}
 \prod_{\substack{i<j\\i\notin S_d,\ j\in S_d}}
 \frac{k_i-k_j+j-i-1}{k_i-k_j+j-i}.
\end{equation}
To verify the formula, the vacuum product is one. An addition of content $d$ moves a particle from $d-1$ to $d$. Fix two colours $i<j$ and put $m=k_i-k_j+j-i$. If colour $i$ moves and colour $j$ has occupations $\alpha,\beta$ at $d,d-1$, the ratio of the new and old factors is
\begin{equation}\label{6.13}
 \left(\frac{m}{m-1}\right)^\alpha
 \left(\frac{m-\alpha}{m+1-\alpha}\right)^\beta .
\end{equation}
For a move of $j$ with $\alpha,\beta$ the occupations of $i$, the ratio is
\begin{equation}\label{6.14}
 \left(\frac{m-1}{m}\right)^{1-\alpha}
 \left(\frac{m+\alpha}{m+\alpha-1}\right)^{1-\beta}.
\end{equation}
A factor with exponent zero is omitted. The factors actually used have positive denominators and numerators by dominance before and after each step. Equal occupations give one. The pairs $(0,1)$ and $(1,0)$ give an addable and a removable corner at content $d$, respectively. In the corner calculation following \eqref{5.12} the corresponding $p$ is $m$ in \eqref{6.13} and $-m$ in \eqref{6.14}. The ratios therefore give precisely the pair contributions to \eqref{6.9}. This proves \eqref{6.12}.

We can now sum over all shape labels without computing the exchanges. For $X=(X_1,\ldots,X_L)$ and $Y=(Y_1,\ldots,Y_L)$ let $h_k$ be the complete symmetric function, $h_0=1$ and $h_k=0$ for $k<0$. Use normalized Haar measure on $U(L)$.

\begin{theorem}\label{11}
For nested tuples with every layer contained in $(M^N)$ the orthogonal kernel is
\begin{equation}\label{6.15}
 \begin{split}
 &\sum_{\pi\subseteq (M^N)^L}\frac{v_\pi(X)v_\pi(Y)}{\gamma_\pi}\\
 &\quad=\int_{U(L)}\det(g)^{-N}
 \det_{\substack{(a,i),(b,j)\\1\le a,b\le L,\ 1\le i,j\le N}}
 \left[g_{ab}\sum_{m=-N}^{M-1}h_{m+i}(X_a)h_{m+j}(Y_b)\right]\,dg .
 \end{split}
\end{equation}
Both sides have a coefficientwise stable limit as $M,N$ increase with $L$ fixed.
\end{theorem}
\begin{proof}
For the coordinate vectors $e_{a,m}$ in the tensor product of \eqref{6.1}, wedge the $NL$ vectors $\sum_m h_{m+i}(X_a)e_{a,m}$ in increasing order of $a$ and then $i$. The coefficient of a balanced occupation $T$ is $\sprod_T(X)$ by Jacobi--Trudi in each colour. The integral of $\det(g)^{-N}$ times the exterior action of $g$ is $\Pi$, by averaging the determinant twist. Pairing the wedge at $X$ with this projection of the wedge at $Y$ gives the determinant of the matrix of pairings in \eqref{6.15}. We use the bilinear extension in the formal alphabets. The same pairing evaluated in the orthogonal path basis gives the left side by theorem~\ref{10}. The stability follows from the empty and full site embeddings.
\end{proof}

At $L=1$ this is the rectangular Cauchy identity. Already at $L=2$ the one-box vector is $(p_{1,1}+p_{2,1})/2$ with norm $1/2$. The resonant right vector is $p_{1,1}$. Thus \eqref{6.15} is the kernel on the orthogonal realization, whereas \eqref{6.7} describes an oblique projector on the original tensor product.

\section{Fusion and a Macdonald Cauchy formula}

There is also a kernel at generic $q,t$ that can be computed by operations on just two alphabets at a time. In this section we include positive integral shifts of the successive spectral ratios. They occur even for a plane partition with no boundary shifts, since reversing the layers brings nonconsecutive parameters next to each other.

\subsection{The local relations}

Take $J_1=I_1=0$ and positive integers $\alpha_a=J_{a+1}-J_a$, $\beta_a=I_{a+1}-I_a$. Set
\begin{equation}\label{7.1}
 u_a=q^{-J_a}s^{-I_a}=q^{-D_a}r^{I_a},\qquad D_a=J_a-I_a .
\end{equation}
In this section a tuple is admissible if
\begin{equation}\label{7.2}
 \lambda^a_i+\alpha_a-1\ge\lambda^{a+1}_{i+\beta_a-1}\qquad (i\ge1,\ a<L).
\end{equation}
This is the open chain of inequalities in the resonant Fock modules of Feigin, Feigin, Jimbo, Miwa and Mukhin~\cite{FFJMM}, with their horizontal and vertical shifts $\alpha_a-1,\beta_a-1$. We use the horizontal polynomial realization. Taking all increments one gives~\eqref{2.5} and nesting. Use $\cP$ for the sum of the admissible projectors and $\mathcal J_{a,a+1}$ for the kernel defined in the same way on the pair $a,a+1$, tensored with the other alphabets. Common scaling of two spectral parameters has no effect on these projectors.

The pairwise inequalities describe a set of labels. Equation~\eqref{7.3} concerns all linear relations among polynomial representatives, including representatives with inadmissible leading labels. Its proof uses a reduction of ordinary tensor products.

\begin{theorem}\label{12}
At~\eqref{7.1} all admissible eigenlines are simple in the full component and give an irreducible quotient with the one-box rules~\eqref{3.6} restricted by~\eqref{7.2}. Its relations are generated locally,
\begin{equation}\label{7.3}
 \ker\cP=\sum_{a=1}^{L-1}\mathcal J_{a,a+1}.
\end{equation}
Modulo these relations the ordinary products $P_\pi^\otimes$ for admissible $\pi$ are also a basis.
\end{theorem}
\begin{proof}
At cut $d$ write $n_a=n_a(d+D_a)$ in the notation of~\eqref{5.1}, using the full negative tail of occupied sites. The shifted version of~\eqref{2.6} is
\begin{equation}\label{7.4}
 (1-r^{-1})[q^d]C_T
 =\sum_a\big(r^{I_a-i_0(d+D_a)}-r^{I_a-n_a}\big).
\end{equation}
Strict increase of $I_a-n_a$ in $a$ is equivalent to~\eqref{7.2}. Indeed $n_{a+1}\le n_a+\beta_a-1$ at every cut compares the $(i+\beta_a-1)$-st shifted particle of the later layer to the $i$-th of the earlier one. The vacuum endpoints are $\min(I_a,J_a+d)$, strictly increasing. As the cut moves, each endpoint stays fixed or moves by one in the same direction as all other moving endpoints. Lemma~\ref{1} therefore applies, including its assertion about a single ordinary move. Simultaneously permuting the spectral parameters and their labelled partitions also preserves simplicity, since it permutes the full list of eigenvalues.

For the corner test consider layers $a<c$. A box $b$ in layer $a$ constrains the box
\[
 b'=b+(J_c-J_a-(c-a),I_c-I_a-(c-a))
\]
in layer $c$, by iteration of~\eqref{7.2}. If $b$ is removable in the target, $b'$ is absent or removable. The argument of the later $\Psi$ in~\eqref{3.4} lies $c-a$ steps southeast of $b'$ on the same diagonal. Thus it is never a pole. For an allowed edge $b'$ is absent and both potential zeros are excluded. For a forbidden removal the box $b'$ in layer $a+1$ is removable, giving a zero.

Conversely, for an ordinary addition at $b'$ to a target in layer $c$, the argument of the earlier $\Psi$ in~\eqref{3.5} is $c-a$ steps northwest of $b$. The earlier layer contains the immediate predecessors of $b$ whenever they lie in the quadrant and $b$ lies there. Hence the argument is either interior or outside the quadrant. If $b$ itself lies outside, the two possible zero locations lie outside as well. For an allowed addition every required $b$ is present. For a forbidden one the missing required box in layer $c-1$ is addable and gives a zero. This proves the regularity and vanishing tests of theorem~\ref{2}. Its projector argument and proof of invariance now apply. The admissible diagrams are ideals for the ordinary relations within each layer together with the additional predecessors just described. These relations are acyclic, as a predecessor between layers always has smaller layer index. The graph is connected by removals to the vacuum, proving irreducibility.

Each pair kernel is invariant under the full action by the tensor product rule. One can check the required invariance under $H,\Up,\Dn$ directly. The two vertices of the pair acquire the same extra creation factor from the earlier alphabets. All modes of their weighted sum preserve its kernel, since commuting its constant term repeatedly with $\Up$ or $\Dn$ for the pair produces each mode up to nonzero scalars. For $\Dn$ the commutator with the creation exponential uses $(1-r)\sum_{h<a}r^{h-1}+r^{a-1}=1$. Later vertices use just the total power sums of the pair, which preserve the kernel by theorem~\ref{2} and its shifted version. Thus the image of the pair kernel in the full quotient is invariant and has no vacuum component. It vanishes by irreducibility.

Finally take an ordinary product failing~\eqref{7.2} at a pair. Modulo the corresponding kernel it equals its pair projection. Every product occurring there has strictly fewer boxes in the later layer by triangularity and the zero diagonal entry of the projection on the offending label. Each replacement decreases $\sum_a a|\lambda^a|$. Repetition leaves only admissible products. Their number equals the dimension of the full quotient, proving both assertions.
\end{proof}

\subsection{The two-layer intertwiner}

Write $\mathcal R(z)$ for the vacuum-normalized interchange of two adjacent Fock parameters with ratio $z=u_2/u_1$, including the flip. We use the simple-pole theorem of Garbali and Negu\c{t}~\cite{GN}. The only possible poles in each finite degree are simple and at $z=q^i s^j$ with $i,j\ge1$.

To specify the convention, order their two tensor factors as our layers $2,1$ and use their spectral parameters $u_2^{-1},u_1^{-1}$. Their ratio is $z$. Their negative Heisenberg modes in these factors act by $r^{-k/2}p_{2,k}$ and $p_{1,k}$ respectively, with positive modes the corresponding Macdonald derivatives. In their notation the current $f(w)$ acts on a single factor of parameter $u_a^{-1}$ by $u_a\eta(w)$. The coproduct is $1\otimes f(w)+f(r^{1/2}w)\otimes\psi^-(w)$ in this representation. Substitution gives exactly $u_1 V_1(w)+u_2 V_2(w)$, since the logarithm of $\psi^-(w)$ on layer one has coefficients $(1-s^k)(1-r^k)p_{1,k}/k$. The logarithmic creation modes of the coproduct are proportional to $p_{1,k}+p_{2,k}$. Thus the intertwiner after the flip exchanges the parameters of $H$ and commutes with $\Up$. All coordinate rescalings are independent of $z$.

For generic $z$, simplicity and the vacuum condition give
\begin{align}
 \mathcal R(z)G_{\lambda,\mu}(u_1,u_2)
 &=c_{\lambda,\mu}(z)G_{\mu,\lambda}(u_2,u_1),\label{7.5}\\
 c_{\lambda,\mu}(z)
 &=\prod_{b\in\lambda}\Psi_\emp(\chi_b/z)^{-1}
   \prod_{v\in\mu}\Psi_\lambda(z\chi_v).\label{7.6}
\end{align}
Indeed the ratio of successive $c$'s is the ratio of the new to the old addition coefficient. Apply~\eqref{3.4} first while building $\lambda$ and then while building $\mu$. This also characterizes the normalized interchange without reference to the Fock conventions. Its inverse is $\mathcal R(z^{-1})$ with the parameters exchanged. In a longer tensor product the same adjacent operator commutes with the terms from earlier layers and with the common extra factor of the pair. It commutes with all the later terms by preservation of the total power sums. Thus it still exchanges the eigenlines, with scalar~\eqref{7.6} since outside factors cancel in the Pieri ratio.

\begin{lemma}\label{13}
At $z=q^{-\alpha}s^{-\beta}$, $\alpha,\beta\ge1$, the kernel of $\mathcal R(z)$ is exactly the pair kernel of theorem~\ref{12}. Its rank in degree $n$ is $p_2(n)-p_2(n-\alpha\beta)$, where $p_2$ counts ordered pairs of partitions and vanishes at negative arguments.
\end{lemma}
\begin{proof}
The interchange is regular at this value of $z$ and the inverse has at most a simple pole by~\cite{GN}. Its nullity therefore equals the vanishing order of its determinant. Indeed over the local ring at this point each elementary divisor has valuation zero or one. By the two unitriangular changes of basis in~\eqref{7.5} the order is the sum of the valuations of~\eqref{7.6}. The order of an individual scalar can be negative.

Put $D=\alpha-\beta$ and
\[
 Y_d=n_\mu(d+D)-n_\lambda(d).
\]
In~\eqref{7.6} the first product is regular and nonzero. For an addable corner of $\lambda$ at content $d$ the zero in the second product occurs if $Y_d\ge\beta$, and the pole if $Y_d\ge\beta+1$. Indeed the corner has row coordinate $n_\lambda(d)$ starting at zero, and the two tested positions in $\mu$ are shifted by $(\alpha-1,\beta-1)$ and $(\alpha,\beta)$. For a removable corner the row coordinate is $n_\lambda(d)-1$ and the two thresholds are interchanged. With $e_d$ denoting occupation of site $d$ by $\lambda$, the order is therefore
\begin{equation}\label{7.7}
 \sum_d(e_{d-1}-e_d)\one_{\{Y_d=\beta\}}
 =\sum_d e_d\big(\one_{\{Y_{d+1}=\beta\}}-\one_{\{Y_d=\beta\}}\big).
\end{equation}
In particular on an admissible pair, for which $Y_d<\beta$ at every cut, the scalar is regular and nonzero.

Group the pairs by their joint site multiplicities after shifting the sites of $\mu$ by $-D$. Read from right to left, ignoring double and empty sites. Every remaining site is a unit step, up for $\mu$ and down for $\lambda$, in a walk from $0$ to $\beta-\alpha$. In each group all walks of this length and endpoint occur. To see this, truncate at a sufficiently negative site $-N$. The particle numbers are $N,N-D$, so any such assignment gives two partitions and preserves their total size by summing the particle positions. The last sum in~\eqref{7.7} counts down-steps from $\beta$ minus down-steps from $\beta+1$.

Let $P_j(v)$ count all walks from $0$ to $j\ge0$ by length. Write $w$ for the first-passage series to $1$. Then $w=v(1+w^2)$, $P_j=w^jP_0$ and $P_0=1/(1-2vw)$ by cutting at first visits and returns. Marking the down-step in the preceding count gives the series
\begin{equation}\label{7.8}
 vP_\beta P_{\alpha-1}-vP_{\beta+1}P_{\alpha}
 =P_{\alpha+\beta},
\end{equation}
since $v(1-w^2)P_0=w$. By reflection after the first visit to $\beta$ this is exactly the number, at each length, of walks reaching $\beta$. These are precisely the inadmissible pairs.

After reflection the particle numbers at the cut $-N$ become $N-\alpha,N+\beta$, with the site multiplicities unchanged. The energy in excess of the two filled intervals starting at $-N$ decreases by
\[
 \binom{N-\alpha}{2}+\binom{N+\beta}{2}
 -\binom{N}{2}-\binom{N-\alpha+\beta}{2}=\alpha\beta.
\]
Conversely all pairs of size $n-\alpha\beta$ encoded with these new particle numbers have endpoint $\alpha+\beta$ and hence hit $\beta$. This gives the stated count.

By simplicity~\eqref{7.5} specializes on every admissible eigenline to a nonzero map onto its reversed line. The rank count shows these lines exhaust the image. Each has a simple eigenvalue even in the unreduced space. The intertwining of $H$ forces all the remaining generalized eigenspaces into the kernel.
\end{proof}

\subsection{Reversal of the layers}

Let $\omega$ reverse the $L$ positions and let $\mathcal R_\omega$ be the product of adjacent interchanges along any reduced expression for $\omega$. The ratio in each factor is taken at the time of the interchange, and the two alphabets then occupy the same two positions with their parameters exchanged. For an admissible tuple put
\begin{equation}\label{7.9}
 c_\pi=\prod_{a<b}c_{\lambda^a,\lambda^b}(u_b/u_a),\qquad
 \check M_\pi=c_\pi\,G_{\omega\pi}(\omega u) .
\end{equation}
Write $b_\lambda=\ip{P_\lambda}{P_\lambda}_{q,t}^{-1}$ for the ordinary inverse Macdonald norm and $\kappa=(1-t)/(1-q)$. The following Gaussian series pairs the two orders of the parameters~\cite{BCS},
\begin{equation}\label{7.10}
 \begin{split}
 E(X,Y)=\exp\Bigg(&\sum_{k\ge1}\frac{1-t^k}{k(1-q^k)}
 \sum_{a=1}^L p_k(X_{L+1-a})\\
 &\hspace{15mm}\times\Big(p_k(Y_a)+(1-r^k)\sum_{b<a}p_k(Y_b)\Big)\Bigg).
 \end{split}
\end{equation}
The degree operator in $X$ is $\mathsf n_X$.

The reverse Cauchy identity at independent parameters~\cite{BCS} will be applied only after passing to the image of the reversal. The kernel equality below makes this passage possible at the shifted ratios.

\begin{theorem}\label{14}
The product $\mathcal R_\omega$ is regular at~\eqref{7.1}, independent of the reduced expression and satisfies
\begin{equation}\label{7.11}
 \ker\mathcal R_\omega=\ker\cP,\qquad
 \mathcal R_\omega M_\pi=\check M_\pi,\qquad
 \Norm_\pi=\kappa^{|\pi|}c_\pi\prod_a b_{\lambda^a}^{-1}.
\end{equation}
Here the squared norm is fixed by~\eqref{3.10} on the admissible quotient. In the image of the reversal the Cauchy kernel is
\begin{equation}\label{7.12}
 \sum_{\pi\ {\rm admissible}}
 \frac{\check M_\pi(X)\check M_\pi(Y)}{\Norm_\pi}
 =\kappa^{-\mathsf n_X}\mathcal R_\omega^X E(X,Y).
\end{equation}
In particular the right hand side requires only the Gaussian series and $L(L-1)/2$ two-layer operations.
\end{theorem}
\begin{proof}
For independent parameters each pair crosses once. Formula~\eqref{7.5} maps a labelled vector to its reversed vector times the product of the pair scalars. This proves independence by the generic basis property. Every evaluated ratio in a reduced word is $q^{-\alpha}s^{-\beta}$ with $\alpha,\beta\ge1$, so all factors are regular. An admissible tuple satisfies the pair condition even for nonconsecutive original positions, with $\alpha=J_b-J_a$, $\beta=I_b-I_a$, by strict endpoint order. Thus~\eqref{7.7} gives a nonzero finite scalar on each pair. The eigenlines before and after reversal are regular and simple by~\eqref{7.4}. The product has rank at least the number of admissible labels. It kills each adjacent pair kernel because a reduced word can start with that interchange, and lemma~\ref{13} applies. Theorem~\ref{12} proves the kernel equality.

Along an admissible addition the ratio of the two $c$'s equals the ratio of the reversed to the original addition coefficient. All other layers now occur on the opposite side of the moving layer. Using the ordinary identity
\[
 \frac{\psi^*_{\lambda+b}(b)}{\psi_\lambda(b)}
 =\kappa\,\frac{b_\lambda}{b_{\lambda+b}}
\]
in~\eqref{3.4}--\eqref{3.5} gives~\eqref{7.11} by induction. In particular the formula proves path independence of the norm also at the shifted parameters.

For independent spectral parameters the reverse Cauchy identity of~\cite{BCS} reads
\[
 E(X,Y)=\sum_T\Big(\prod_a b_{\lambda^a}\Big)
 G_T(X;u)G_{\omega T}(Y;\omega u).
\]
In each degree apply the sum of the generic projectors for the labels satisfying~\eqref{7.2} in $X$. The projected expression is regular, term by term in this restricted sum, by~\eqref{7.4}. Specialize it and apply $\mathcal R_\omega^X$. The inserted projection can be removed on the left by the kernel equality. On the right use~\eqref{7.9} and~\eqref{7.11} and scale by $\kappa^{-\mathsf n_X}$. This proves~\eqref{7.12} without specializing any singular summands individually.
\end{proof}

For example at $L=2$ and $u_2/u_1=r$ the interchange sends $p_{1,1}$ and $p_{2,1}$ to $(p_{1,1}+p_{2,1})/(1+r)$ and $r$ times this vector, respectively. The degree-one kernel in~\eqref{7.12} is $U_1(X)U_1(Y)/(1+r)$, where $U_1$ is the total power sum. Thus fusion changes the kernel even though the input series is independent of the spectral parameters.

\subsection{The two boundary weights at the Schur point}

The Schur limit of~\eqref{7.12} has a determinant integral also for the shifted profiles. We give the two boundary weights explicitly. Choose integers $C,N,M$ sufficiently large. Put
\begin{equation}\label{7.13}
 \tau_a=C+a-1-I_a,\qquad N_a=N-D_a,\qquad
 \rho_a=\tau_a+N_a=C+N+a-1-J_a .
\end{equation}
Both $\tau$ and $\rho$ are partitions. Take $N_a$ particles of colour $a$ with sites $\lambda_i^a-i-D_a$ in $[-N,M-1]$. This describes a rectangular truncation in each layer, with $N_a$ rows and $M+D_a$ columns. In a block of fixed site multiplicities use~\eqref{6.6} and prepend the irreducible module $V_\tau$. Let $J$ tensor an occupation on the left with a unit highest vector $v_\tau$. Denote by $\Pi_\rho^+$ the orthogonal projector onto the highest vectors of weight $\rho$ in this enlarged space. If $\nu$ is a partition of length at most $L$, set
\begin{equation}\label{7.14}
 \Delta_\nu(g)=\prod_{a=1}^L
 \det(g_{ij})_{1\le i,j\le a}^{\,\nu_a-\nu_{a+1}},\qquad \nu_{L+1}=0.
\end{equation}

\begin{theorem}\label{15}
After reversing the alphabets in both arguments of~\eqref{7.12}, its limit at $r=1$ is the kernel of the matrix $J^\dagger\Pi_\rho^+J/\gamma_\emp$ in the product Schur basis, with
\begin{equation}\label{7.15}
 \gamma_\emp=\prod_{i<j}\min\left(1,\frac{J_j-J_i}{I_j-I_i}\right).
\end{equation}
More explicitly the rectangular truncation of the kernel is
\begin{equation}\label{7.16}
 \begin{split}
 \frac{\dim V_\rho}{\gamma_\emp}\int_{U(L)}
 &\overline{\Delta_\rho(g)}\,\Delta_\tau(g)\\
 {}\times&\det_{(a,i),(b,j)}
 \left[g_{ab}\sum_{m=-N}^{M-1}
 h_{m+i+D_a}(X_a)h_{m+j+D_b}(Y_b)\right]dg ,
 \end{split}
\end{equation}
where $1\le i\le N_a$, $1\le j\le N_b$. This specializes to~\eqref{6.15} for unit increments.
\end{theorem}

\begin{proof}
Use first $u_a=q^{-D_a}e^{\epsilon z_a}$ with independent slopes, then $z_a=I_a$. The pole argument of lemma~\ref{5} still works. A binomial with zero constant term and zero linear term at the specified slopes would vanish identically on~\eqref{7.1}. The blocks of the zeroth order Hamiltonian are the shifted site multiplicities by~\eqref{7.4}, or directly by summing $q^{j-i-D_a}$ over the boxes. The matching intervals of lemma~\ref{7} are now intervals of shifted cuts. With $n_a$ as in~\eqref{7.4}, the diagonal at a cut up to a fixed scalar is
\begin{equation}\label{7.17}
 -\tfrac12\sum_a n_a(n_a-1-2I_a).
\end{equation}
For the right recursion the coefficient of the linear part of the gap in~\eqref{5.10} becomes $n_a^\pi-I_a$, a strictly decreasing list. For the left recursion at the first differing site the coefficients in~\eqref{5.11} become $k_a-I_a$ with $k_a$ the counts just before that site. They too are strictly decreasing. Thus the proof of theorem~\ref{8} gives finite vectors $w_\pi,l_\pi$ with the same triangular supports in shifted sites. Admissible Pieri factors have finite nonzero limits. For equal shifted contents the compared weights differ by powers of $r$, and the corner test excludes identical monomials in both the numerator and the denominator.

The paths now run from $\tau$ to $\rho$ and have intermediate weights $\tau+n(d)$, dominant precisely by~\eqref{7.2}. On the cut including the initial factor $V_\tau$, use the adjoint of~\eqref{6.11}. Its last term kills every highest vector. After contraction by $J^\dagger$ its action in~\eqref{6.2} reduces to the adjoint exchange on the sites and diagonal~\eqref{7.17}, up to a scalar. Indeed a lowering operator on the initial factor gives zero against $v_\tau$, and replacing $n_a$ by $\tau_a+n_a$ in~\eqref{6.3} gives~\eqref{7.17} up to constants on a block.

Write $v_\pi^+$ for the orthogonal projection of $J\sprod_\pi$ onto the final highest line of its path, $\gamma_\pi=\|v_\pi^+\|^2$. The highest component argument of theorem~\ref{10} gives the nonzero leading entry and the lower support. The cut equations just established and biorthogonality then give
\begin{equation}\label{7.18}
 l_\pi=J^\dagger v_\pi^+/\gamma_\pi,\qquad
 \Pi_\rho^+J w_\pi=v_\pi^+ .
\end{equation}
The total one-site shifts commute with the colour action, also after prepending $V_\tau$. Their adjointness proves $\Norm_\pi|_{r=1}=\gamma_\pi/\gamma_\emp$ as in~\eqref{6.8}--\eqref{6.9}. Adding empty or full sites identifies these projections isometrically, so boundary sites can always be chosen outside the degrees used.

The product for $\gamma_\pi$ is~\eqref{6.12} with the shifted sites and $k_i=\tau_i+n_i(d+1+D_i)$, where $n_i(\cdot)$ on the right has the unshifted argument convention of~\eqref{5.1}. To check ratios, in~\eqref{6.13}--\eqref{6.14} the value of $m$ now equals $I_j-I_i$ plus the difference of the two particle counts just before the site. This is precisely the exponent difference at equal shifted content in the two corner factors. It remains to check one absolute value.

For a step from a highest weight $\xi$ adding a single particle of colour $j$, the squared projection of $v_\xi\otimes e_j$ onto the corresponding highest line is
\begin{equation}\label{7.19}
 \prod_{i<j}\frac{\xi_i-\xi_j+j-i-1}{\xi_i-\xi_j+j-i}.
\end{equation}
Restrict to the $\GL_j$-module generated by $v_\xi$ on the first $j$ colours. A highest vector there of the indicated weight is highest also in the full tensor product, since all raising operators from outside the first $j$ colours kill this subspace. Take the partial trace over $\C^j$ of the orthogonal projection onto the summand obtained by adding to row $j$. By Schur's lemma this trace is scalar, equal to the ratio of the new to the old $\GL_j$ dimensions. At $v_\xi$ only the $e_j$ term contributes, because the other weights are strictly above the highest weight of the summand. The dimension formula~\cite{FH} gives~\eqref{7.19}.

Now place the $N_1$ particles of the first colour at the highest sites, then those of the second colour, and so on with one particle per site, increasing $M$ if necessary. This path stays dominant since the final weight is dominant. Successive projections onto its highest components multiply the squared coefficients~\eqref{7.19}. At every prefix the elementary tensor already has the highest weight of that prefix. This verifies the product for one path, and hence for all paths by the ratios and connectivity. For the vacuum, colour $j$ starts to be occupied at site $-1-D_j$. A pair $i<j$ contributes only when $D_j<D_i$. Its factors telescope from $I_j-I_i$ down to $J_j-J_i$, proving~\eqref{7.15}.

Finally the single-line projection of~\eqref{7.10} in the $X$ variables at $r=1$ gives $w_\pi(X)l_\pi(\omega Y)$ by the Hall Cauchy identity. Thus $G_{\omega\pi}(\omega u)$ tends to $l_\pi$ with the alphabets reversed, and $c_\pi$ tends to $\gamma_\pi/\gamma_\emp$ by~\eqref{7.11}. Equations~\eqref{7.12} and~\eqref{7.18} give the asserted matrix. The unit highest matrix coefficient of $V_\nu$ is~\eqref{7.14}, by realizing its highest vector as a tensor of highest exterior vectors. Schur orthogonality gives $\Pi_\rho^+$ by averaging against $(\dim V_\rho)\overline{\Delta_\rho(g)}$. Contracting the first factor supplies $\Delta_\tau(g)$. The determinant is the same wedge calculation as in theorem~\ref{11}, with the two indicated shifts of the complete functions. When the increments are one, both weights are rectangular and their determinant powers reduce to $\det(g)^{-N}$.
\end{proof}

\section{Polynomial coordinates and the product}

For an ordinary partition the product on symmetric functions is fixed in advance. In the quotient of theorem~\ref{2}, invariance under the toroidal algebra only specifies certain multiplication operators. We choose a polynomial subalgebra mapping bijectively to the quotient. This determines a product, for which we can ask whether any set of polynomial generators gives a Gaussian pairing.

For $k\ge1$ put $U_k=\sum_a p_{a,k}$ and use the centred variables
\begin{equation}\label{8.1}
 \widetilde p_{a,k}=p_{a,k}-\frac{r^{(a-1)k}}{[L]_{r^k}}U_k .
\end{equation}
For $1\le b\le\min(m,L)$ define
\begin{equation}\label{8.2}
 \Theta_{m,b}(p)=\frac1{b!}\sum_{a=1}^L
 \sum_{\substack{k_1+\cdots+k_b=m\\ k_j\ge1}}
 p_{a,k_1}\cdots p_{a,k_b}.
\end{equation}
In particular $\Theta_{m,1}=U_m$. Write $\A_L$ for the algebra generated by the $U_m$ and $\Theta_{m,b}(\widetilde p)$ with $b\ge2$. At $r=1$ the same algebra is generated by the uncentred $\Theta_{m,b}(p)$. Indeed centring then subtracts a common series from each of the $L$ series $\sum_{k\ge1}p_{a,k}x^k$, and the binomial expansion is triangular in $b$.

\begin{theorem}\label{16}
The displayed generators of $\A_L$ are algebraically independent. The restriction
\begin{equation}\label{8.3}
 \cP:\A_L\longrightarrow\cV_L
\end{equation}
is an isomorphism of graded vector spaces for generic $q,t$, on the continuous Schur specialization, and in the generic additive limit. The transported product on $\cV_L$ is commutative and associative. Multiplication by $\cP U_k$ is the action induced by $U_k$. At $r=1$ the map $\Pi:\A_L\to\im\Pi$ is also an isomorphism, and the coordinates of $M_\pi$ under \eqref{8.3} specialize to $\Pi^{-1}v_\pi$ with the inverse taken on $\A_L$.
\end{theorem}
\begin{proof}
First take $r=1$. Put $j_a(x)=\sum_{k\ge1}p_{a,k}x^{k-1}$. For each $b=1,\ldots,L$ the coefficient of $x^u$ in $\sum_a j_a(x)^b/b!$ is $\Theta_{u+b,b}$. The Jacobian of these coefficients in increasing $u$ is block triangular. Its diagonal block in the variables $p_{a,u+1}$ is $(p_{a,1}^{b-1}/(b-1)!)_{b,a}$. Its determinant is a nonzero Vandermonde multiple. This proves independence for each finite set of coefficients and hence for the whole algebra. The Hilbert series
\begin{equation}\label{8.4}
 \prod_{m\ge1}(1-z^m)^{-\min(m,L)}
\end{equation}
counts plane partitions of height at most $L$ by MacMahon's box formula~\cite{MM}. By the paths of \eqref{6.6} it also counts singlets.

We prove that orthogonal projection of these polynomials onto the singlet space has full rank. The invariant fermion bilinears used here are the free-field realization of differential operators on the circle~\cite{FKRW}. We give the length argument since a character equality alone would not prove the statement about this projection. In the stable exterior space let $\psi^\dagger_{a,i}$ create and $\psi_{a,i}$ contract the basis vector at site $i$ of colour $a$. The vacuum fills all negative sites. For $m>0$ the operator
\begin{equation}\label{8.5}
 T_m(z)=\sum_{a=1}^L\sum_{i\in\Z} z^i\psi^\dagger_{a,i+m}\psi_{a,i}
\end{equation}
commutes with the colour action. The sum is finite on every occupation vector. In the balanced sector its bosonic expression is
\begin{equation}\label{8.6}
 [x^m]\frac1{z-1}\sum_a
 \exp\left(\sum_{k\ge1}\frac{1-z^{-k}}k x^k p_{a,k}\right)
 \exp\left(\sum_{k\ge1}(z^k-1)x^{-k}\partial_{a,k}\right).
\end{equation}
For completeness, in one colour take the generating series over all displacements, with the diagonal vacuum sum $\sum_{i<0}z^i=1/(z-1)$ interpreted as a rational function. The unweighted shifts by $k$ and $-k$ are $p_k$ and $k\partial_{p_k}$ by the signed ribbon rule. Commutation of the generating series with $p_k$ on its right gives $(z^k-1)x^{-k}$ times that series. Commutation with $k\partial_{p_k}$ on its left gives $(1-z^{-k})x^k$ times the series. These identities follow directly from the matrix unit commutators, retaining the filled diagonal term. They determine the action on the vacuum from its constant coefficient and then on every polynomial. The exponentials in \eqref{8.6} have precisely these commutators and vacuum coefficient.

Give a power-sum monomial length equal to the number of its factors. In $[(z-1)^{b-1}]T_m(z)$ the increase in length is at most $b$. An increase of exactly $b$ comes only from $b$ creations and no derivative, and equals multiplication by $\Theta_{m,b}(p)$. Take products of these coefficient operators in any one fixed order and apply them to the vacuum. The resulting singlets have highest length terms given by the corresponding monomials in $\Theta$. They are independent and exhaust the singlet space by \eqref{8.4}. Pair them with the $\Theta$ monomials in the tensor Hall form in order of length. Different lengths are orthogonal, so the matrix is block triangular, with the positive definite Gram matrices of equal-length monomials on the diagonal. This proves that $\Pi$ restricts to an isomorphism. By \eqref{6.7} the kernel of $\cP|_{r=1}$ is exactly the kernel of $\Pi$. This gives the Schur assertions.

In any degree the coordinate matrix of the projected centred monomials in the basis $M_\pi$ is regular at $r=1$ with nonzero determinant there. Thus the generic statement, including algebraic independence, follows. To see that the same argument applies after \eqref{4.4}, take $q=e^\epsilon$, $r=e^{\epsilon h_3}$, $h_2=-1-h_3$. As shown after lemma~\ref{5}, we can use binomial denominators after imposing \eqref{2.5}. Regularity at $r=1$ then cancels every residual factor $r-1$. Equivalently, the remaining factors of $1-r^v$ after removing $r-1$ are units near $r=1$.

For $u\ne0$ the leading term of $1-q^u r^v$ on this curve is $-\epsilon(u+vh_3)$ and remains of first order at $h_3=0$. The numerator argument after lemma~\ref{5} therefore allows $h_3=0$ after the additive limit. This gives the Schur values, independent of $q$ by lemma~\ref{9}. The same reasoning applies to the norms by \eqref{3.10} and to \eqref{8.1}, whose denominators tend to $L$. The additive determinant is consequently nonzero for generic slopes. A common scaling of the $h_\alpha$ only rescales $\epsilon$. Finally $U_k$ preserves the kernel by theorem~\ref{2}, so its multiplication on representatives agrees with its action on the quotient. This property persists in the limits.
\end{proof}

Here is a finite formula for the structure constants and the kernel in the polynomial coordinates. Denote the monomials in the generators by $Z^\alpha$, with degree understood, and let $T_{\pi\alpha}$ be the coefficient of $P^\otimes_\pi$ in $\cP_\pi Z^\alpha$. Set $S_\pi=\sum_\alpha (T^{-1})_{\alpha\pi}Z^\alpha$. In this notation
\begin{align}
 S_\pi S_\rho&=\sum_{\nu} c_{\pi\rho}^{\nu} S_\nu,\qquad
 c_{\pi\rho}^{\nu}=\sum_{\alpha,\beta}
 (T^{-1})_{\alpha\pi}(T^{-1})_{\beta\rho}T_{\nu,\alpha+\beta},\label{8.7}\\
 \mathcal K(Z,Z')&=\sum_{\pi}\frac{S_\pi(Z) S_\pi(Z')}{\Norm_\pi}.
 \label{8.8}
\end{align}
Thus every entry in \eqref{8.7} can be evaluated using \eqref{2.7} and ordinary symmetric functions. This matrix formula does not imply positivity. At the Schur point $T_{\pi\alpha}=\ip{v_\pi}{Z^\alpha}/\gamma_\pi$. Applying $\Pi$ to both sets of polynomial representatives in the kernel gives \eqref{6.15} in stable degree. Transport by \eqref{8.3} fixes the product explicitly. In particular it would require a separate argument to compare \eqref{8.7} with a prescription that replaces generators by ordered operators.

Even signs of structure constants need care. Write $x,y,z$ for the two-box row, column and vertical stack, and $\rho$ for the single-layer square $(2,2)$. At $r=1$ and $L\ge2$,
\begin{equation}\label{8.9}
 S_x=\frac{1}{L}\sum_a s_{(2)}(X_a),\qquad
 S_y=\frac{1}{L}\sum_a s_{(1,1)}(X_a),\qquad
 S_z=\binom{L}{2}^{-1}\sum_{a<b}p_{a,1}p_{b,1}.
\end{equation}
Each of the first two sums is a single particle move summed over colours, with a fixed ribbon sign. The last sum moves a pair of colours from $-1$ to $0$. These vectors are the projections of the corresponding occupations, since each block has one path and colour permutations give equal coefficients. All three belong to the chosen polynomial algebra.

\begin{proposition}\label{17}
For every $L\ge2$ at the Schur point,
\begin{equation}\label{8.10}
 c_{xy}^{\rho}=-\frac{L-1}{2L}.
\end{equation}
No nonzero diagonal rescaling of the basis makes all structure constants nonnegative.
\end{proposition}
\begin{proof}
The right vector of $\rho$ is the single occupation $\sprod_\rho$. The two new particles are at $1,0$ and the holes at $-1,-2$, all of colour one. Its projection is $v_\rho$ by \eqref{6.7}. In the determinant-twisted group average the diagonal coefficient is $\int |g_{11}|^4\,dg=2/(L(L+1))$. The coefficient at a row in colour $a$ and a column in a different colour $b$ is
\begin{equation*}
 -\int |g_{a1}|^2 |g_{b1}|^2\,dg=-\frac1{L(L+1)}.
\end{equation*}
Indeed the moves $-1\to1$ and $-2\to0$ applied in that order to one colour give the square with positive sign. In distinct colours the second move crosses the still occupied site $-1$ and contributes a minus sign. The group action on particles and holes supplies $g$ and its dual. The two integrals follow from the uniform unit column of $g$, or from its fourth moments. In the same colour $s_{(2)}s_{(1,1)}$ has zero coefficient at $s_{(2,2)}$ by Pieri. The $L(L-1)$ distinct-colour terms of \eqref{8.9}, divided by $L^2$ and by the diagonal coefficient $\gamma_\rho$, give \eqref{8.10}.

Every edge coefficient for multiplication by $S_{\Box}=U_1/L$ is strictly positive by \eqref{6.8} and the corner limits. If $S_\pi$ is rescaled by $a_\pi$, nonnegativity along these edges forces $a_\pi/a_{\Box}^{|\pi|}$ to be positive real, by induction from the vacuum. The degree-preserving ratio $a_x a_y/a_\rho$ is then positive and cannot change the sign of \eqref{8.10}.
\end{proof}

There is a part of the kernel that does factor as an exponential. Denote by $\mathcal K_{\mathrm{rel}}$ the kernel of the subalgebra in the centred generators alone, with the restricted form. Use parentheses for the quotient form of \eqref{3.10}, pulled back to $\A_L$.

\begin{proposition}\label{18}
In the coordinates \eqref{8.1}--\eqref{8.2} the kernel factors as
\begin{equation}\label{8.11}
 \mathcal K(Z,Z')=
 \exp\left(\sum_{k\ge1}\frac{U_k U'_k}{c_k}\right)
 \mathcal K_{\mathrm{rel}}(Z,Z'),\qquad
 c_k=k\left(\frac{1-t}{1-q}\right)^k
       \frac{1-q^k}{1-t^k}[L]_{r^k}.
\end{equation}
The specialization at $r=1$ has $c_k=kL$.
\end{proposition}
\begin{proof}
In the horizontal normalization of~\cite{BCS}, with $\zeta^2=r$, the Heisenberg generators act for $k>0$ by
\begin{align}
 a_{-k}&=-\zeta^{-Lk/2}(1-s^k)(1-r^k)U_k/k,\notag\\
 a_k&=-\zeta^{-Lk/2}(1-q^k)(1-r^k)
              \sum_a r^{(a-1)k}\partial_{a,k} .\label{8.12}
\end{align}
One may extend scalars for the common prefactors. The horizontal anti-involution of~\cite{BCS} fixes $x_0^\pm$ and sends $a_k$ to $-a_{-k}$. Compose it with the grading rescaling so that $a_{-k}$ goes to $-\lambda^k a_k$, $\lambda=-(1-s)/(1-q)$, and $a_k$ to $-\lambda^{-k}a_{-k}$. This still fixes both zero modes. On the four generators it agrees with the adjoint of \eqref{3.10}. Indeed $x^-_0$ is diagonal since it commutes with the simple $H$ on the quotient, and \eqref{8.12} for $k=1$ gives $\Up^*=\Dn$. Generation proves the assertion on every mode. Substitution of \eqref{8.12} gives
\begin{equation}\label{8.13}
 U_k^*=k\left(\frac{1-t}{1-q}\right)^k\frac{1-q^k}{1-t^k}
               \sum_a r^{(a-1)k}\partial_{a,k}=c_k\partial_{U_k}
 \quad\text{on }\A_L .
\end{equation}
The last equality uses \eqref{8.1}. In particular the weighted derivative kills every centred variable and preserves the chosen representatives. Moving powers of $U_k$ across the pairing now gives a tensor product form with factorials $n!c_k^n$ in mode $k$. This also proves nondegeneracy on the centred factor. Summing the factorial series proves \eqref{8.11}. All statements extend by regular specialization where the limiting form stays nondegenerate.
\end{proof}

The degree-four discrepancies in~\cite{MorC,MT} concern particular choices of three-dimensional Schur functions. We fix the section of theorem~\ref{16} and the induced pairing. In this algebra the obstruction persists under every change of homogeneous polynomial generators. A Gaussian kernel here means the exponential of a bilinear expression pairing generators of the same degree in the two copies. This condition fixes the pairing on all products by Wick contraction.

\begin{theorem}\label{19}
For $L\ge2$ the product of theorem~\ref{16} admits no homogeneous polynomial generators making the full kernel Gaussian, at the Schur point, for generic Macdonald parameters or for generic additive parameters. In the Schur specialization set
\begin{equation}\label{8.14}
 A=\sum_a p_{a,1}^2-U_1^2/L .
\end{equation}
Then
\begin{equation}\label{8.15}
 (A,A)=2(L-1),\qquad
 (A^2,A^2)-2(A,A)^2=\frac{16(L-1)}{L+1}.
\end{equation}
\end{theorem}
\begin{proof}
Use the tensor Hall norm $\|\cdot\|$ at $r=1$, so that $(F,F)=\|\Pi F\|^2$ on the representatives. Put $B=\sum_a p_{a,1}^2$ and $C=\sum_a p_{a,1}p_{a,3}$. By expansion of \eqref{8.6},
\begin{equation}\label{8.16}
 [(z-1)]T_2(z)+\tfrac32 U_2
   =\tfrac12 B+\sum_{a,k\ge1} k p_{a,k+2}\partial_{a,k}.
\end{equation}
The operator on the left is invariant. Acting on $1$ and on $B$ shows that $B$ and $B^2+4C$ are singlets. Total power sums commute with the colour action by the signed shift realization. Hence $A$ is a singlet and
\begin{equation}\label{8.17}
 (1-\Pi) A^2=-4(1-\Pi)C .
\end{equation}
In the Hall form the $L$ variables $p_{a,1}$ have the usual factorial norms. An orthogonal change separates their sum and writes $A$ as a sum of $L-1$ squares. Consequently $\|A\|^2=2(L-1)$ and $\|A^2\|^2=8(L-1)(L+1)$.

It remains to evaluate the projection in \eqref{8.17}. The one-colour identity $p_1p_3=s_{(4)}-s_{(2,2)}+s_{(1,1,1,1)}$ separates three site occupations. The sums over colours of the first and last shapes are singlets, each being one fixed particle move summed over all colours. For $B_{22}=\sum_a s_{(2,2)}(X_a)$ the two holes are at $-2,-1$ and the two new particles at $0,1$, all of one colour. After the determinant twist, each new particle transforms by $g$ and each hole by its dual. The matrix coefficient between colours $b$ and $a$ is $g_{ab}^2\overline{g_{ab}}^{\,2}$. This also follows by the two complementary $(L-1)$-minors at the holes, whose cofactor signs cancel. Therefore
\begin{equation}\label{8.18}
 \|\Pi B_{22}\|^2=\int_{U(L)}\sum_{a,b}|g_{ab}|^4\,dg
              =\frac{2L}{L+1}.
\end{equation}
The last identity uses a uniform unit column in $\C^L$, whose squared first coordinate has density $(L-1)(1-x)^{L-2}$ on $[0,1]$. Since $\|B_{22}\|^2=L$, subtracting $16(L-2L/(L+1))$ from $\|A^2\|^2$ proves \eqref{8.15}.

There is one generator of degree one. In a Gaussian form any degree-two vector orthogonal to $U_1^2$ is a linear combination of degree-two generators and must satisfy $(A^2,A^2)=2(A,A)^2$. By \eqref{8.13} the centred polynomial $2\Theta_{2,2}(\widetilde p)$ is orthogonal to $U_1^2$ for every parameter choice under consideration. It equals \eqref{8.14} at $r=1$. Its discrepancy is a rational function regular there with nonzero value. The specialization argument in theorem~\ref{16} also gives this value at $h_3=0$ after the additive limit. Thus the discrepancy is nonzero generically in both families.
\end{proof}

For $L=1$ the centred factor is absent. The obstruction concerns polynomial changes preserving the chosen multiplication and grading. An arbitrary isometry chosen separately in each degree would have no reason to preserve the square in \eqref{8.15}.

\section{A four-box obstruction to positivity}

One might try to change the product in~\eqref{8.7} to remove the negative coefficient in~\eqref{8.10}. We show that a four-box obstruction persists for every product compatible with the one-box creation and annihilation rules in the following sense. Write $e_\pi$ for the labelled basis in the relevant specialization and set $U=\overline\Up$, $D=\overline\Dn$, $u=Ue_\emp=\eta e_{\Box}$, with $\eta=[L]_r$. Consider graded products with unit $e_\emp$ satisfying
\begin{equation}\label{9.1}
 u\cdot v=v\cdot u=Uv,\qquad
 D(v\cdot w)=Dv\cdot w+v\cdot Dw .
\end{equation}
The product of theorem~\ref{16} satisfies these conditions by~\eqref{8.13}. The support condition of interest is
\begin{equation}\label{9.2}
 [e_\rho](e_\lambda\cdot e_\mu)=0
 \qquad\text{unless }\lambda\cup\mu\subseteq\rho .
\end{equation}
It holds for ordinary Littlewood--Richardson multiplication.

\begin{theorem}\label{20}
Let $L\ge2$. At generic Macdonald parameters, in the generic additive limit and at the continuous Schur specialization, no product satisfying~\eqref{9.1} obeys~\eqref{9.2} even on pairs of two-box shapes. Consequently no associative product satisfying~\eqref{9.1} has nonnegative structure constants in any diagonal normalization. Here nonnegativity over a complex specialization means that all rescaled constants are real and nonnegative. In particular, if an associative product realizes $U$ by multiplication and the given pairing has a Gaussian kernel in homogeneous polynomial generators, its structure constants cannot all be made nonnegative by diagonal rescaling.
\end{theorem}

\begin{proof}
Use $i,j,k$ for the three positive coordinate steps from the origin. Denote by $X_i$, $X_{ij}$ and $R=X_{ijk}$ the diagrams consisting of the origin and the indicated neighbours. In this proof a shape in a product means its basis vector. Write $A_i(T),B_i(T)$ for the forward and reverse coefficients on adding neighbour $i$ to $T$. All coefficients used below are nonzero. Since $[D,U]=\eta I$, comparison of the off-diagonal entries gives
\begin{equation}\label{9.3}
 B_i(T+j)=\frac{B_i(T)A_j(T)}{A_j(T+i)}
\end{equation}
whenever the two neighbours can be added in either order. The commutator also follows from~\eqref{9.1} by applying $D$ to $u\cdot v$.

Suppose~\eqref{9.2} holds. In $D(X_i\cdot X_k)$ the coefficient of $X_{jk}$ can then come only from $R$, since the missing neighbour $i$ must be present before removal. The coefficient of $X_{ij}$ likewise comes only from $R$. Write $C=[R](X_i\cdot X_k)$. The derivation rule gives
\begin{equation}\label{9.4}
 \eta C=\frac{B_i(\Box)A_j(X_k)}{B_i(X_{jk})}
       =\frac{B_k(\Box)A_j(X_i)}{B_k(X_{ij})}.
\end{equation}
For the first denominator use~\eqref{9.3} along additions $j,k$ starting from $\Box$, and for the second along $j,i$. Cancelling the common factors forces
\begin{equation}\label{9.5}
 A_i(X_j) A_k(X_{ij})=A_k(X_j)A_i(X_{jk}) .
\end{equation}
Thus the two paths through this square would have identical weights, independently of any rescaling of its vertices.

Write $\tau_i,\tau_j,\tau_k$ for the corresponding parameters among $q,s,r$. The ratio of the two sides of~\eqref{9.5} is $g(\tau_k/\tau_i)$ by~\eqref{3.8}. It differs from one at generic parameters, since the function in~\eqref{3.11} satisfies
\begin{equation}\label{9.6}
 f(z)-f(1/z)=(1-q)(1-s)(1-r)\frac{z(1+z)}{(1-z)^3}.
\end{equation}
For the additive kernel the corresponding difference at $x=h_k-h_i$ is $2h_1h_2h_3/x^3$. At the Schur point one must take the resonant limit of the edges themselves. With $i,j,k$ the column, row and layer steps respectively the four coefficients on the left and right of~\eqref{9.5} are $1,L-1$ and $L-1,2$. In fact the two requirements on $C$ in~\eqref{9.4} are then $C=2/L$ and $C=4/L$. This proves the failure of support without assuming associativity.

For an associative nonnegative product, the square of the rescaled one-box vector is a positive combination of all three rescaled two-box vectors, by the nonzero one-box edges. Multiplying this square by a two-box vector on either side gives a scalar multiple of $U^2$ on that vector. The result is supported on diagrams containing it. No term can cancel in the nonnegative expansion, so~\eqref{9.2} follows for all two-box pairs. This gives the contradiction. Finally a Gaussian kernel makes the adjoint of multiplication by a degree-one generator a constant times its partial derivative. The degree-one space is one-dimensional and $D=U^*$, so the second condition in~\eqref{9.1} is automatic in that case.
\end{proof}

\section{Operators on representatives}

The polynomial section in theorem~\ref{16} raises a question independent of its construction. For which polynomials $f$ does the class of $fP$ depend only on the class of $P$ for every tensor polynomial $P$? We answer it for all the boundary shifts of~\eqref{7.1}, together with the analogous question for ordinary differential operators. The distinction between an ordinary multiplier and the action of a higher bosonic mode has been noted in~\cite{WWB,WZW}. Here the test for descent is imposed on every representative of every class.

Let $\mathfrak D$ be the algebra of finite sums of words in
\begin{equation}\label{10.1}
 b_{a,k}=p_{a,k},\qquad b_{a,-k}=k\partial_{a,k},
 \qquad k>0 .
\end{equation}
Here $\mathfrak D$ denotes the Weyl algebra on the tensor alphabets, with no infinite sums over modes. Give $b_{a,j}$ filtration degree $|j|$, adding these degrees in a word. Use normal order with positive indices to the left. Commutators of generators are scalars, so the associated graded algebra is a polynomial ring. Put
\begin{equation}\label{10.2}
 B_k=\sum_a b_{a,k}=U_k,\qquad
 B_{-k}=\sum_a r^{(a-1)k} b_{a,-k}\quad(k>0).
\end{equation}
In both limiting theories put $r=1$ in~\eqref{10.2}.

\begin{theorem}\label{21}
For every finite $L$ and all the shifts in~\eqref{7.1}, the operators $P\in\mathfrak D$ preserving $\ker\cP$ form precisely the algebra generated by the $B_j$ in~\eqref{10.2}. This holds at generic Macdonald parameters, on the continuous Schur specialization and in the generic additive limit. In filtration at most $b$ the dimension is
\begin{equation}\label{10.3}
 \sum_{l=0}^b [z^l]\prod_{k\ge1}(1-z^k)^{-2}.
\end{equation}
For plane partitions without boundary shifts it suffices to check the matrix blocks of $\cP P(1-\cP)$ with both source and target degrees at most $2b^2$.
\end{theorem}

The restriction to finite sums is essential. For example the grading operator $\mathsf n$ acts on the quotient and requires infinitely many modes. The result also allows derivatives of any finite order in the selected modes.

\subsection{The highest weight condition}

Invariance under~\eqref{10.2} follows from the Heisenberg action~\eqref{8.12} and theorems~\ref{2} and~\ref{12}, and passes to the limits. For the converse we start at the Schur point. Use the tensor Hall transpose denoted by $\dagger$, so $b_{a,j}^\dagger=b_{a,-j}$. In each degree let $W=(\ker\cP)^\perp$ and take the graded direct sum. Then $P$ preserves the kernel exactly when $P^\dagger W\subseteq W$. Orthogonality here can equally be taken for the bilinear extension of the real Hall form.

In the notation of~\eqref{7.13},~\eqref{7.18} describes $W$ in each block of site multiplicities as the contractions against $v_\tau$ of highest vectors of weight $\rho$ in the enlarged tensor product. For $1\le i<L$ put $E_i=E_{i,i+1}$ on the occupation factors, now allowing intermediate colour weights outside the original sector. For every $w\in W$,
\begin{equation}\label{10.4}
 E_i^{\tau_i-\tau_{i+1}+1} w=0 .
\end{equation}
Indeed on an enlarged highest vector $E_i$ acting on the occupations is minus the action on the initial factor $V_\tau$. Upon contraction its powers act by powers of the opposite root operator on $v_\tau$, giving~\eqref{10.4}. The bound is independent of the number of sites. For each fixed $i$ choose a nonzero $w$ in a single block with $E_i^h w\ne0$ for the largest possible $h$ over all of $W$. Block projections commute with the colour action, so such a choice is possible. For the unshifted case $h=0$ and we take the vacuum.

Padding by empty sites on the right and full sites on the left does not change these assertions. A full site contributes a determinant twist and shifts $\rho$ by $\one=(1,\ldots,1)$. Choose $m$ distinct full sites $l_j$ far to the left and $m$ distinct empty sites $s_j$ far to the right of the chosen block. The vector
\begin{equation}\label{10.5}
 w_{\boldsymbol s}=\prod_{j=1}^m
   \left(\sum_{a=1}^L\psi^\dagger_{a,s_j}\psi_{a,l_j}\right)w
\end{equation}
lies in $W$. Each factor commutes with the colour action, so we can apply it before contraction. At any new particle site the colour space is $V=\C^L$ and a hole in a full site carries $V^*$ after removing the determinant factor. Thus~\eqref{10.5} is $w$ tensored with the identity in $\operatorname{End}(V^{\otimes m})$. Concretely, use the products of the displayed fermion pairs with independent particle and hole colours as a tensor basis. The order of the pairs is fixed, and this convention absorbs the exterior signs. The action on the added tensor is by commutator with the sum of the matrix units on its $m$ factors.

\subsection{Separated particle moves}

Put $Q=P^\dagger$ and let $F$ be its highest symbol, of filtration degree $b>0$, in commuting variables $y_{a,k}$ with $k\ne0$. Take any list of nonzero signed displacements $d_1,\ldots,d_m$ such that $\sum_j|d_j|=b$. Use~\eqref{10.5}, choosing the intervals with endpoints $s_j$ and $t_j=s_j+d_j$ disjoint and separated from all other occupied sites. They may be placed in increasing order with one interval starting at the next integer after the preceding interval ends.

Project $Qw_{\boldsymbol s}$ to the block with the same site multiplicities except for the moves $s_j\to t_j$. We claim that this component is $w$ tensored with a diagonal matrix $D$ in the added factors at the new positions. Its entry at a list of colours $c=(c_1,\ldots,c_m)$ is
\begin{equation}\label{10.6}
 D_{cc}=[x_1^{|d_1|}\cdots x_m^{|d_m|}]
 \left.F\right|_{\displaystyle
 y_{a,k}=\sum_{j:\,c_j=a,\ k d_j>0} x_j^{|k|}} .
\end{equation}

To prove the claim, each $b_{a,k}$ moves one particle of colour $a$ by $k$ sites, with the exterior sign, by the signed ribbon rule used in~\eqref{8.6}. The filtration degree of a word counts the total number of unit cuts crossed with multiplicity, in either direction. For the prescribed target the sum of the absolute net crossings is exactly $b$, since the intervals are disjoint. Thus any contributing word has degree $b$, crosses no cut outside the intervals and makes precisely one crossing in the prescribed direction at each internal cut. The original occupation factors and all holes stay fixed. Inside each interval only the one particle moves, monotonically. A move along an empty interval replaces its creation index without any additional sign in the basis of~\eqref{10.5}. This follows also from the commutator of $\psi^\dagger_{a,v+k}\psi_{a,v}$ with $\psi^\dagger_{a,v}$, with the residual term killing the empty site. Assigning each letter of the word to the particle it moves now gives exactly the coefficient in~\eqref{10.6}.

The projected vector belongs to $W$ by the hypothesis and the block decomposition. The largest exponent for which $E_i$ can act nontrivially on it is at most $h$. But if the commutator action on $D$ is nonzero, let $l\ge1$ be the last nonvanishing power of that action. The power $h+l$ on the tensor product has exactly one surviving term, the tensor of the last nonzero powers with coefficient $\binom{h+l}{h}$. This contradicts maximality of $h$. It follows that $D$ commutes with the sum of the $E_i$ in the added factors. This test can be made separately for every $i$, choosing $w$ anew. Formula~\eqref{10.6} is independent of that choice. A diagonal matrix with these commutations has equal entries on words differing by the change of one $i+1$ to $i$. Such changes and their reverses connect all colour lists. Consequently $D$ is scalar.

It follows that $F$ depends only on the sums $\sum_a y_{a,k}$. Indeed put
\begin{equation}\label{10.7}
 F_0(y)=F\left(y_{1,k}\leftarrow\sum_a y_{a,k},\
                   y_{a,k}\leftarrow0\ (a>1)\right)
\end{equation}
with simultaneous substitutions for every $k$. The coefficient in~\eqref{10.6} for $F_0$ equals the value for $F$ with all particles in colour one. We have proved equality for all lists. To see that these tests separate symbols, evaluate each of the $2L$ sets of variables, one per sign and colour, on power sums of $b$ independent variables, with different sets disjoint. Every monomial of total degree $b$ after this evaluation is one of the tests, ignoring unused variables. The first $b$ power sums in $b$ variables are algebraically independent. Hence $F=F_0$.

Subtract from $Q$ the normally ordered expression with this symbol in the total modes. It preserves $W$ by~\eqref{10.2} at $r=1$. Induction on the filtration, allowing a scalar at zero, proves the converse at the Schur point. For the unshifted test we may take $l_j=-j$ and place the consecutive intervals from site zero. Both $s_j,t_j$ are at most $j-1+\sum_{a\le j}|d_a|$. Thus each of the input and output degrees is at most
\begin{equation}\label{10.8}
 \sum_{j=1}^m\left(2j-1+\sum_{a\le j}|d_a|\right)
 \le m^2+mb\le 2b^2 .
\end{equation}
Only the tested matrix blocks are used in this argument.

\subsection{Deformation and multiplication}

In each filtration bound, preservation of the kernel is a family of homogeneous linear conditions on a finite-dimensional coefficient space, given by the entries of $\cP P(1-\cP)$. At the Schur point a finite subset realizes their rank, even in the shifted case. A nonzero minor stays nonzero over the generic field by regularity of the projectors. For the additive statement these projectors have the required specialization at $h_3=0$ after the additive limit. Indeed the argument of theorem~\ref{6} applies to~\eqref{7.1}: simplicity in theorem~\ref{12} cancels every identically vanishing factor of~\eqref{4.1}, and the remaining denominators are products of nonzero binomials $1-q^u r^v$ up to units. The independent-slope construction gives the required numerator order. Regularity of the shifted Schur limit by theorem~\ref{15} then removes the residual factors $r-1$, so that the argument following~\eqref{8.6} applies unchanged. Thus the same rank lower bound holds for the generic additive limit. Conversely the normally ordered monomials in~\eqref{10.2} are independent by their symbols and attain~\eqref{10.3} in all three cases. This proves theorem~\ref{21}.

\begin{corollary}\label{22}
The polynomials whose ordinary multiplication descends to the quotient are exactly the polynomials in the total power sums $U_k$. The kernel contains no nonzero polynomial ideal.
\end{corollary}
\begin{proof}
Intersect the algebra in theorem~\ref{21} with the multiplication operators, using uniqueness of normal order. If $f\F_L\subseteq\ker\cP$, then $f$ is such a multiplier and belongs to the kernel. On polynomials in $U_k$, the operator $B_{-k}$ acts by $k[L]_{r^k}\partial_{U_k}$. Applying suitable products of these operators to a nonzero $f$ in the kernel would put a nonzero constant there, contradicting the vacuum projection.
\end{proof}

For instance $2\Theta_{2,2}(\widetilde p)$ at $L>1$ defines multiplication using the section~\eqref{8.3}. Its ordinary multiplication on arbitrary representatives cannot descend. Also, no change of a lift by a nonzero polynomial in the kernel is invisible on every possible second factor.
\section{Conclusion}

For independent $q,t$, each nested label gives a simple eigenvalue of the horizontal Macdonald operator on the full tensor product at geometric spectral weights. Simplicity for the neighbouring tuples is what permits the quotient Pieri rule without dividing by a singular change of basis. It also leads to a linear implementation of the exchange of the slicing axis when the height boundary is accounted for.

At the Schur point a resonant exchange of two particles decides whether a pure Schur product survives the limit. The right vector records transfers to earlier layers. Its dual is an orthogonal path vector in the determinant representation of the colour group. The two realizations have the same quotient coordinates but different embeddings into symmetric functions. Their distinction accounts for the four-box term in \eqref{1.1}.

For $L>1$ and the polynomial representatives of theorem~\ref{16} the total power sums give a free Heisenberg factor and the remaining generators carry a non-Gaussian pairing. For a general product realizing creation by multiplication and annihilation by a derivation, containment of both factors already fails in degree four. The ratio of the two paths in a single square detects the failure. The determinant integral computes the entire Schur kernel after projection. At generic $q,t$ the reversal gives the Cauchy formula~\eqref{7.12} in its own image. Among finite polynomial differential operators, precisely the total Heisenberg algebra respects the kernel, also for shifted boundary weights. This explains the need to specify representatives even for ordinary multiplication. Passing from this realization to the polynomial coordinates still requires a change of basis. A direct rule for the constants in~\eqref{8.7} avoiding matrix inversion remains open. Identifying it with any particular ordered product of higher-spin modes would require checking the actions of those modes on products in addition to their vacuum vectors.

\end{document}